\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,textwidth=6.18in,textheight=9in,headheight=14pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{microtype,booktabs,fancyhdr,xcolor}
\usepackage{hyperref}
\pdftrailerid{}
\input{glyphtounicode}
\definecolor{ink}{RGB}{22,55,81}
\definecolor{link}{RGB}{13,77,113}
\newcommand*{\Contributor}{Erdit Hoxha}
\newcommand*{\ContributorORCID}{0009-0002-3463-0775}
\newcommand{\PaperTitle}{A lower bound for the worst Gaussian Benjamini-Hochberg false discovery rate}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
 pdftitle={\PaperTitle},pdfauthor={\Contributor},
 pdfsubject={Gaussian probability},
 pdfkeywords={multiple testing, Gaussian dependence, false discovery rate, likelihood ratios, spiked random matrices, Gaussian processes}}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\RR}{\mathbb R}
\newcommand{\FDR}{\operatorname{FDR}}
\newcommand{\FDP}{\operatorname{FDP}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\operatorname{op}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\HS}{\mathrm{HS}}
\newcommand{\idx}{\mathcal J}

\newcommand{\cW}{\mathcal W}
\newcommand{\cV}{\mathcal V}

\newcommand{\calH}{\mathcal H}
\newcommand{\mix}{\Pi}
\newcommand{\vlog}{\mathsf L}

\newcommand{\wt}{\widetilde}
\newcommand{\one}{\mathbf 1}
\newcommand{\suc}{\mathcal S}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\atanh}{\operatorname{arctanh}}
\newcommand{\coef}{0.0990055}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}A lower bound for the worst Gaussian\\[4pt]
Benjamini--Hochberg false discovery rate\par}
\medskip
{\large\Contributor\par}
{\small\href{https://orcid.org/\ContributorORCID}{ORCID \ContributorORCID}\par}
\medskip{\small AI-generated preprint \enspace$\cdot$\enspace Independent human review pending}
\end{center}

\begin{abstract}
For ordinary Benjamini--Hochberg testing at level $q$, we construct
jointly Gaussian scores with positive-definite correlation matrix
and false discovery rate at least $\coef\,q\log(1/q)$ for all
sufficiently small $q$. This holds separately for right-sided and
two-sided testing, with a fraction of true nulls tending to one.
The dimension is finite at each level and may grow with $1/q$.
Rank-one shifts in Gaussian matrices generate peaks in the conditional
null counts. A finite collection of Gaussian alternatives makes the
procedure select the intended peak. We bound the frequency of the
peaks using a Gaussian process conditioned on two equal values and
give an interval certificate for the constant.
\end{abstract}

\section{The lower bound}\label{sec:main}
Let $Z\sim N_m(\mu,\Sigma)$ with $\Sigma\succ0$ and $\Sigma_{ii}=1$.
Write $\phi,\Phi,Q$ for the standard normal density, distribution
function and upper tail. Fix one convention throughout.
\[
\begin{array}{c|cc}
 &\text{true null}& p\text{-value}\\ \hline
\text{right-sided}&\mu_i\le0& Q(Z_i)\\
\text{two-sided}&\mu_i=0& 2Q(|Z_i|)
\end{array}
\]
At $0<q<1/2$ the Benjamini--Hochberg procedure \cite{BH} takes
the largest $R\ge1$ with at least $R$ values at most $qR/m$.
Reject all values at most $qR/m$. If no rank qualifies, put $R=0$
and reject none. Write $V_0$ for the number of true nulls rejected and
\[
 \FDP=\frac{V_0}{R\vee1},\qquad \FDR=\E\FDP,\qquad
 D=\log(1/q),\qquad \mathfrak F(q)=\sup_{m,\mu,\Sigma}\FDR ,
\]
where the supremum runs over all finite dimensions and all parameters
as above. All logarithms are natural.

\begin{thm}\label{th:main}
For each convention,
\begin{equation}\label{eq:numeric}
     \liminf_{q\downarrow0}\frac{\mathfrak F(q)}{q\log(1/q)}
                \ \ge\ \coef .
\end{equation}
The construction uses only zero true-null means and strictly positive
false-null means. The proportion of true nulls tends to one.
\end{thm}

\paragraph{Context.}
Lei \cite{Lei} studied inflation under Gaussian dependence. Wei
\cite[Theorem~2.1]{Wei} gave an upper bound of order $qD$.
For centered Gaussian true nulls with arbitrary alternatives,
Meng \cite[Theorem~2]{Meng} obtained leading coefficient one.
The lower bound in \cite[Theorem~1]{Hoxha} has coefficient $10^{-5}$
when all scores are jointly Gaussian. The coefficient in
\eqref{eq:numeric} is more than $9900$ times that bound. We give
the construction and all estimates used here.

\subsection{An analytic form of the bound}
For $b>0$ let $\mathcal X_b$ be a centered Gaussian process on $\RR$,
zero at zero, with increment variance $\cV_b(t-s)$. Put
\begin{align*}
 \cV_b(t)&=b\log\cosh(t/2),\\
 p_b(h)&=\Prob\{\mathcal X_b(t)<\cV_b(t)/2
                  \text{ for every }t\in h\mathbb Z\setminus\{0\}\},&
 \calH_b&=\lim_{h\downarrow0}p_b(h)/h .
\end{align*}
Existence is proved in Section~\ref{nv:sec}. From now on the design
uses the exact parameters $b=8573/1000$ and $\rho=17/21$.

\begin{thm}\label{th:family}
Under the restrictions in Theorem~\ref{th:main},
\begin{equation}\label{eq:ratio}
 \liminf_{q\downarrow0}\frac{\mathfrak F(q)}{qD}\ \ge\
 \mathcal R_* :=
 \frac{\rho\calH_b+(1-\rho)\calH_9}
      {\rho(2+b/4)+(1-\rho)17/4}
 =\frac{17\calH_b+4\calH_9}{17(3+b/4)} .
\end{equation}
\end{thm}

Theorem~\ref{th:main} follows from Theorem~\ref{th:family} and
the strict numerical bound on $\mathcal R_*$ in
Section~\ref{nv:sec}. The strict inequality also gives the stated
finite-level conclusion in the abstract.

\subsection{How the construction selects a rank}
Suppose that at a large score $Y$ the number of true-null
exceedances divided by its mean is close to a likelihood
ratio $\mix_s(W)$, with $s=Y/S$ for some scale $S$ and common
Gaussian input $W$. At a BH rejection threshold the false
discovery proportion is then close to $q\mix_s(W)$ when almost
all hypotheses are true. The threshold itself must be forced by
the alternatives. The proof separates three tasks.
\begin{enumerate}
\item Specify several likelihoods at $s_j=1-e^{-jh}$.
At an observation drawn with the $j$th likelihood as density,
the selected score comparisons favor $j$ with probability
at least $p_b(h)-o(1)$
or $p_9(h)-o(1)$, depending on the interval of times. The
estimates in Sections~\ref{sec:matrix}--\ref{sec:sets} yield
disjoint sets carrying this much probability.
\item On the $j$th set arrange a BH crossing near $Ss_j$ while
ruling out crossings at smaller scores, which would give larger
ranks. The linear comparisons in Section~\ref{sec:linear}
separate observations that need different decisions. The
construction in Section~\ref{sec:construction} converts these
comparisons into fixed affine Gaussian scores with integer
multiplicities.
\item Integrate over the disjoint sets. The identity between
weighted probabilities and probabilities under a shifted law
adds the contributions of order $D/h$ possible times.
Section~\ref{nv:sec} evaluates the resulting bound by controlling
returns of the limiting Gaussian process.
\end{enumerate}

\section{Time, dimensions and shifts}\label{sec:parameters}
Use $b,\rho$ from \eqref{eq:ratio}. Set
\[
  v=\tfrac12(b-8),\qquad
  d=\tfrac{17}4+(\tfrac v2-\tfrac14)\rho,\qquad
  T=\frac{D}{d+\tau}
\]
with fixed $0<\tau<1/100$. Choose
\[
  0<\eta<\min(\rho,1-\rho)/10,\qquad
  0<\eps<\tau/100,\qquad 0<\gamma<\eta\tau/100.
\]
For fixed $h>0$ use the grid $t_j=jh$, $s_j=s(t_j)$, $s(t)=1-e^{-t}$,
with index sets
\[
 \idx_1=\{j:2\eta T\le t_j\le(\rho-\eta)T\},\qquad
 \idx_2=\{j:(\rho+\eta)T\le t_j\le T\},\qquad
 \idx=\idx_1\cup\idx_2 .
\]
We call the indices early and late, respectively. All estimates
involving $T$ first take $q\downarrow0$, with these choices fixed.
The integer $J$ and positive $\beta$ used for the comparisons
are also fixed independently of $q$.
Constants may depend on fixed parameters. Write $\lesssim$
for an inequality up to such a constant, and $\asymp$ for
bounds in both directions. The value of a positive exponent
$c$ in $O(e^{-cT})$ may decrease between displays.

\subsection{A prior specifying the null loadings}
For a matrix of size $m'$ encode its real upper triangle by
a vector $g$, putting
\[
 H(g)_{il}=g_{il}/\sqrt{m'}\ (i<l),\qquad
 H(g)_{ii}=\sqrt{2/m'}\,g_{ii},\qquad H(g)_{li}=H(g)_{il}.
\]
A block consists of these $m'(m'+1)/2$ coordinates.
For a uniform unit vector $u$ in $\RR^{m'}$ define $V(u)$ by
\[
     H(V(u))=uu^\top,\qquad
     V(u)\cdot V(u')=(m'/2)(u^\top u')^2 .
\]
Thus $\|V(u)\|^2=m'/2$.
Set
\[
     n=\lceil e^{(3+\eps)T}\rceil,\qquad
     n_0=\lceil e^{(3+\eps)\rho T}\rceil,\qquad
     p_*=\sqrt{\log T}.
\]
Independently of a standard Gaussian $W$ in the combined
dimension, draw a shift vector $B$ by the following rules.
All unit vectors are independent of each other and of the choices
of active blocks.
\begin{enumerate}
\item Use eight blocks of size $n$, each shifted by $V(u)$.
These form the core.
\item For $\Delta=T^{-2}$ take strata
$r=\eta T+i\Delta\le\rho T$, $i=0,1,\ldots$. In stratum $r$ use
\begin{equation}\label{eq:pulse}
 a_r=\sqrt{1-2e^{-r}},\qquad p_r=e^{-(3/4+\beta)r},\qquad
 N_r=\left\lfloor \frac{v\Delta\sqrt{1-a_r^2}}{p_r^2}\right\rfloor .
\end{equation}
There are $N_r$ blocks of size $n_0$. Each receives shift
$a_r V(u)$ with probability $p_r$, zero otherwise, independently.
We call these the pulse blocks. Choose $0<\beta<\eps/10$
sufficiently small as specified in Section~\ref{sec:linear}.
\item Take $M=\lfloor e^{\rho T/4}\rfloor$ blocks of size $n$.
At one uniformly chosen address, independent of the other groups,
use $V(u)$ and at all the others use zero. We call this group
the last group.
\item Append one scalar coordinate with shift $p_*$.
\end{enumerate}

The core will give increment variance $\cV_8$ throughout.
The pulses add $\cV_{2v}$ at early times. A late index will
identify the active block in the last group and use it to add
$\cV_1$. The scalar coordinate distinguishes the orientations.

Write $m_0$ for the dimension of $W$. For large $T$,
\begin{equation}\label{eq:dimensions}
        m_0=o(e^{4D}),\qquad
        \sup\|B\|^2\le e^D .
\end{equation}
Indeed $N_r\lesssim\Delta e^{(1+2\beta)r}$ and
$m_0\lesssim(M+8)n^2+\sum_r N_r n_0^2$. For the norm, just
one of the last $M$ blocks is active, so
$\sup\|B\|^2\lesssim n+\sum_r N_r n_0\lesssim
 e^{(3+\eps)T}+e^{(4+\eps+2\beta)\rho T}$. Both exponents
are below $4T<dT$.
These estimates include simultaneous activation of all the
pulse blocks. The law of $B$ is used to specify deterministic
proportions of loadings. No shift is sampled in the final
multiple test.

\subsection{Likelihoods and margins}
Write $\Gamma$ for the law of $W$. For $0\le s\le1$ let
\[
  \Lambda_s^\xi(w)=\E_B e^{\xi sB\cdot w-s^2\|B\|^2/2},
  \qquad
  \mix_s=\frac1{|\suc|}\sum_{\xi\in\suc}\Lambda_s^\xi ,
\]
where $\suc=\{+1\}$ for one tail and $\{+1,-1\}$ for two.
We define $\Lambda_s^\xi$ for either sign even in the one-tail
calculation.
We call the law $P_j^\xi$ of $W+\xi s_jB$ the planted law
at $j,\xi$. Its density relative to $\Gamma$ is $\Lambda_{s_j}^\xi$.
Every two vectors in the support of $B$ have nonnegative inner
product. This property will control likelihoods with opposite signs.

We will obtain a cap $\exp(F(t_l)+\gamma T)$ on $\mix_{s_l}$,
where
\begin{equation}\label{eq:height}
    F(t)=2t+\tfrac v2\min(t,\rho T)+\tfrac14(t-\rho T)_+.
\end{equation}
In particular $F(T)=(d-2)T$. Define the margins
\begin{equation}\label{eq:alpha}
  \alpha_j=
  \begin{cases}
    \min\{e^{-(3+\tau/3)T+t_j},e^{-(3+\tau/3)\rho T}\},
                                                  &j\in\idx_1,\\
    e^{-(3+\tau/3)T+t_j},                         &j\in\idx_2 .
  \end{cases}
\end{equation}
They obey, uniformly,
\begin{equation}\label{eq:margin}
     Dq=o(\min_j\alpha_j),\qquad
     q e^{F(t_j)+\gamma T}=o(\alpha_j).
\end{equation}
For the first exponential in the minimum and for late indices
use that $F(t)-t$ increases. For the other exponential use
\[
     (2+v/2+3)\rho=d,\qquad
          \gamma+\rho\tau/3<\tau .
\]
Consequently the endpoint $\rho=17/21$ is allowed with our
strictly positive slack $\tau$.

\section{Matrix estimates}\label{sec:matrix}

Here $N=m'$ denotes the size of one matrix, either $n$ or $n_0$.
For the matrix part of its likelihood put
\[
 \lambda_x(g)=\E_u e^{x V(u)\cdot g-Nx^2/4},\qquad
 \vlog_x(g)=\log\lambda_x(g),\qquad K(x,y)=-\tfrac12\log(1-xy).
\]
The arguments $x,y$ are strengths, and $u$ is uniform on the unit
sphere. We use $V(u)\cdot g=(N/2)u^\top H(g)u$. Let $G$ denote
the standard Gaussian input to one matrix and $\E_0$ expectation
under the base law. Fix
\[
       (3+\eps)^{-1}<\kappa<1/3,\qquad d_*=N^{-\kappa}.
\]
All strengths used for this matrix in the comparisons are in
$[0,1-d_*]$. Indeed $1-s_j\ge e^{-T}$ for the larger matrices
and $1-a_r s_j\ge e^{-\rho T}$ for the smaller ones.
Overwhelming probability means failure $O_A(N^{-A})$ for every
fixed $A>0$. In this section $c>0$ in bounds $O(N^{-c})$ may
decrease between displays.

\begin{prop}\label{mx:main}
For independent $G,u$, with overwhelming probability,
\begin{equation}\label{eq:onespike}
    \vlog_l(G+xV(u))=\vlog_l(G)+K(l,x)+O(N^{-c})
\end{equation}
simultaneously for $0\le x,l\le1-d_*$. On the same event, for
$C=H(G+xV(u))$ and for its negative, $R_l(C)=(1+l^2)I-lC$
is positive definite and
\begin{align}
  &\|C\|_{\op}\le2+d_*^2/10,\qquad
   \#\{i:2-|\lambda_i(C)|\le a\}\lesssim N a^{3/2}
                        \quad(d_*^2\le a\le5),\label{eq:edge}\\
  &\vlog_l(H^{-1}(C))=\frac{Nl^2}4-\tfrac12\log\det R_l(C)
             +\tfrac12\log(1-l^2)+O(N^{-c}).\label{eq:saddle}
\end{align}
Here $\lambda_i(C)$ are the eigenvalues of $C$. In
\eqref{eq:onespike} and \eqref{eq:saddle} we can use
$c=(1-3\kappa)/3$, independently of $\beta$.

Under the base law, the field $\vlog_l(G)$ admits a Gaussian
comparison with mean $-K(l,l)/2$ and covariance $K$. This means
that for any scalar linear combination of finitely many coordinates
with sum of absolute coefficients at most a fixed constant, the
two expectations of a bounded smooth test $f$ of this combination
differ by at most $C N^{-c}\|f\|_{C^3}$. The norm uses suprema
of derivatives through order three, including order zero.
\end{prop}

We prove this in several steps. The scale $N(1-l)^3$ enters
through a perturbation of a deterministic tridiagonal matrix.
The change of measure in \eqref{eq:onespike} will then give the
Gaussian comparison without a separate limit theorem for log
determinants.

\subsection{Unshifted matrices}

Fix $0<\zeta<(1-3\kappa)/20$.
For $C=H(G)$ we first prove that, with overwhelming probability,
uniformly for $0\le l\le 1-d_*/4$, writing $\delta_l=1-l$,
\begin{align}
 &R_l(C)\succeq \tfrac12\delta_l^2 I,\qquad
   \tr R_l(C)^{-1}=N+O(N^\zeta \delta_l^{-2}),\notag\\
 &\tr R_l(C)^{-2}=\frac{N}{1-l^2}+O(N^\zeta \delta_l^{-4}).
                                                        \label{mx:trace}
\end{align}
We write $A\succeq B$ when $A-B$ is positive semidefinite.

\paragraph{The deterministic matrix.}
Let $J$ have zero diagonal and successive off-diagonal entries
$a_i=\sqrt{1-i/N}$, $1\le i<N$, on both sides of the diagonal.
All other entries are zero. If $a_0=1$, $a_N=0$ and
$x_0=x_{N+1}=0$, then
\[
 x^\top(2I-J)x
 =\sum_{i=0}^N a_i(x_i-x_{i+1})^2
          +\sum_{i=1}^N (2-a_{i-1}-a_i)x_i^2 .
\]
Here $2-a_{i-1}-a_i\ge i/(2N)$. For $i\le N/2$ the weight
$a_i$ is bounded below by $1/\sqrt2$, and for the remaining
differences the squares are controlled in sum by the second term.
Thus $\|J\|_{\op}\le2$ by the same bound on $-J$ after alternating
signs. Also, with $\|\nabla x\|^2=\sum_{i=0}^N(x_i-x_{i+1})^2$,
\begin{equation}\label{mx:form}
   \|\nabla x\|^2+\sum_{i=1}^N(\delta_l^2+i/N)x_i^2
                              \lesssim x^\top R_l(J)x .
\end{equation}
Indeed $R_l(J)=\delta_l^2I+l(2I-J)$, and for $l<1/2$ its lower
bound $\delta_l^2I$ alone suffices. Writing $A=R_l(J)^{-1}$ we obtain
\begin{equation}\label{mx:diag}
    A_{ii}\lesssim(\delta_l^2+i/N)^{-1/2},\qquad
    \sum_i A_{ii}^2\lesssim N\log N .
\end{equation}
For the first bound use $A_{ii}=\sup_{x\ne0}x_i^2/(x^\top R_l(J)x)$
and telescope the squares from $i$ to $N+1$, giving
$x_i^2\le2(\sum_{j=i}^N x_j^2)^{1/2}\|\nabla x\|$.

The monic characteristic polynomials $P_k$ of the bottom $k$
by $k$ submatrices of $J$ satisfy $P_0=1$, $P_1(z)=z$ and
\[
       P_{k+1}(z)=zP_k(z)-(k/N)P_{k-1}(z).
\]
This follows by expanding in the first row. Differentiation
and induction give $P_k'=kP_{k-1}$ and hence
$P_N''-NzP_N'+N^2P_N=0$. For $z>2$ put
$g=P_N'(z)/(NP_N(z))=N^{-1}\tr(zI-J)^{-1}$.
Thus
\[
               g^2-zg+1=-g'/N>0.
\]
Since $g\sim1/z$ at infinity and $g$ is continuous, it is
smaller than the smaller root of $t^2-zt+1=0$.
For $0<l<1$ take $z=l+1/l$ and $b_j=N^{-1}\tr A^j$.
Then $g=lb_1<l$, $g'=-l^2b_2$, $g''=2l^3b_3$.
The last equation for $g$ and its derivative yield
\[
 (1-b_1)(1-l^2b_1)=l^2 b_2/N,\qquad
 (1+l^2-2l^2 b_1)b_2=b_1-2l^2 b_3/N .
\]
In particular $b_2\le (1-l^2)^{-1}$, so that $1-b_1\le1/(N\delta_l^2)$.
Using also $b_3\le \delta_l^{-2}b_2$ in the second identity gives
$|b_2-(1-l^2)^{-1}|\lesssim1/(N\delta_l^4)$.
These estimates include $l=0$ by continuity.

\paragraph{The random perturbation.}
The base matrix is orthogonally similar in law to $J+X$.
The real symmetric tridiagonal matrix $X$ has independent entries
on and just above the diagonal, of respective laws
\[
           \mathcal N(0,2/N),\qquad
           \frac{\chi_{N-i}-\sqrt{N-i}}{\sqrt N}\quad(1\le i<N)
\]
where $\chi_k$ is the length of a standard Gaussian vector of
dimension $k$. To see this, rotate the part of the first column
below its diagonal entry to its length times the first coordinate
vector in the remaining space. The independent trailing symmetric
matrix has density proportional to $\exp(-N\tr C^2/4)$ on that
space. Conditionally on the first column its law is unchanged
by this orthogonal conjugation. Continue in the trailing space.

Each entry $Z$ satisfies $\Prob\{\sqrt N|Z|>t\}\le2e^{-c t^2}$
for $t>0$ with an absolute $c>0$. Indeed the moment generating
function of $\chi_k^2$ is $(1-2s)^{-k/2}$ for $s<1/2$.
Optimizing the exponential bound at $kr^2$ gives
$\exp[-k(r^2-1-2\log r)/2]$ for the respective tails
$r>1$ and $0<r<1$, with $r^2-1-2\log r\ge(r-1)^2$.
Also
\[
       |\E X_{i,i+1}|\lesssim \frac1{\sqrt{N(N-i)}}
\]
by $2\sqrt k\,\E(\sqrt k-\chi_k)=\E(\chi_k-\sqrt k)^2$.
For independent entries $Z_j$ from the upper triangle,
real $t_j$ and $p\ge2$,
\begin{equation}\label{mx:lp}
 \left\|\sum_j t_j(Z_j-\E Z_j)\right\|_{L^p}
          \le C\sqrt{p/N}\left(\sum_j t_j^2\right)^{1/2}.
\end{equation}
In fact Jensen's inequality bounds the centered exponential
moment of $Z$ by that for $Z-Z'$ with $Z'$ an independent copy.
This symmetric difference has moments of order $2k$ bounded by
$k!(C/N)^k$ by the tail estimate. Expanding the exponential
and using $(2k)!\ge(k!)^2$ gives a bound $\exp(Cs^2/N)$
at parameter $s$. Multiply the bounds and optimize Markov's
inequality to get a Gaussian tail, then integrate it to obtain
\eqref{mx:lp}. One can use the next even integer for $p$.

With overwhelming probability each sum over a consecutive
interval of $m$ entries, on the diagonal or on the upper
off-diagonal, has absolute value at most $C N^\zeta\sqrt{m/N}$.
This follows from the same tail bound and a union over at most
$2N^2$ intervals, since the absolute means sum to $O(\sqrt{m/N})$
on each interval. Let $L=\lceil d_*^{-1}\rceil$ and divide the
index set into intervals of lengths between $L$ and $2L$,
combining the last remainder with its neighbor. On each interval
subtract the average entry. The remaining partial sums are
$O(N^\zeta\sqrt{L/N})$ and the full sum vanishes. Summation
by parts against $x_i^2$ or $x_i x_{i+1}$ thus gives
\[
 |x^\top Xx|\lesssim N^\zeta\left(
             \frac{\|x\|^2}{\sqrt{NL}}+
             \sqrt{\frac L N}\|x\|\|\nabla x\|\right).
\]
The first term bounds the averages. For the second use
Cauchy--Schwarz on the successive differences of the squares
or products. By \eqref{mx:form}, uniformly on the extended
range in \eqref{mx:trace},
\begin{equation}\label{mx:op}
   \|A^{1/2}X A^{1/2}\|_{\op}
         \lesssim N^\zeta (N d_*^3)^{-1/2}=o(1).
\end{equation}
This proves the positive lower bound in \eqref{mx:trace}.

\paragraph{Perturbing the traces.}
For fixed $l$ in the extended range put $Y=A^{1/2}X A^{1/2}$.
With $p\ge2$,
\begin{equation}\label{mx:hs}
  \big\|\|Y\|_{\HS}\big\|_{L^p}
   +\sum_{j=1}^2 \delta_l^{2j}\|\tr(A^{j+1}X)\|_{L^p}
                                     \lesssim\sqrt{p\log N},
\end{equation}
where $\HS$ denotes the Hilbert--Schmidt norm. For the centered
entries, \eqref{mx:lp} applies also with matrix coefficients and
the Hilbert--Schmidt norm. Square the bound for each coordinate
and use the triangle inequality in $L^{p/2}$ for the sum of
squares. Each coefficient of $X_{ik}$ in $Y$ has norm at most
$2\sqrt{A_{ii}A_{kk}}$. The same holds in absolute value for its
coefficient in $\delta_l^{2j}\tr(A^{j+1}X)$ by $\|A\|_{\op}\le \delta_l^{-2}$.
The sum of the squared bounds over all $i$ and $k=i,i+1$ is
$O(N\log N)$ by \eqref{mx:diag}. The means contribute at most
\[
 C\sum_{i<N}\frac{\sqrt{A_{ii}A_{i+1,i+1}}}{\sqrt{N(N-i)}}
             \lesssim \sum_{i<N}\frac1{\sqrt{i(N-i)}}=O(1),
\]
proving \eqref{mx:hs}.

For $\wt{Y}=(I-lY)^{-1}-I$, \eqref{mx:op} gives
$\|\wt{Y}\|_{\HS}\le2\|Y\|_{\HS}$ and
$\tr(\wt{Y}-lY)\le2\|Y\|_{\HS}^2$ with $\wt{Y}-lY$ positive semidefinite,
by diagonalizing $Y$. Inserting
$R_l(J+X)^{-1}=A^{1/2}(I+\wt{Y})A^{1/2}$ now gives for $j=1,2$
\[
 \tr R_l(J+X)^{-j}
   =\tr A^j+jl\tr(A^{j+1}X)+O(\delta_l^{-2j}\|Y\|_{\HS}^2).
\]
Indeed the linear terms in $\wt{Y}-lY$ cost at most
$j\|A\|_{\op}^j\tr(\wt{Y}-lY)$. For $j=2$ use also
$|\tr(A\wt{Y}A\wt{Y})|\le\|A\|_{\op}^2\|\wt{Y}\|_{\HS}^2$.

Apply \eqref{mx:hs} on a mesh of spacing at most $N^{-10}$
with $O(N^{10})$ nodes, taking $p=\lceil\log N\rceil$ and
threshold $N^{\zeta/2}$ in Markov's inequality. The failure
probability decreases faster than any power. With the deterministic
trace estimates this proves \eqref{mx:trace} at the nodes.
All entries of $X$ are bounded by one with overwhelming probability,
so $\|J+X\|_{\op}\le5$ there. The derivatives in $l$ of the
two traces have size $O(N\delta_l^{-6})$ by the positive lower bound
already proved. This extends \eqref{mx:trace} to the full range.
The same estimates hold simultaneously for $-H(G)$ by symmetry.

\subsection{Adding one or two directions}

Let $C_0=H(G)$ and let $U$ be an orthonormal frame of one or
two columns independent of $G$. With overwhelming
probability,
\begin{equation}\label{mx:frame}
       U^\top R_l(C_0)^{-1}U=I+O(N^{-c}\delta_l)
                          \qquad(0\le l\le1-d_*/4).
\end{equation}
By orthogonal invariance of $C_0$ the law for a single
direction is the same for every fixed unit vector, so we
may use a uniform one. In that case condition on $C_0$ and use
$g/\|g\|$ in its eigenbasis, with independent standard normals
$g_i$. For deterministic coefficients $b_i$ we have
\[
 \Prob\left\{\left|\sum_i b_i(g_i^2-1)\right|
      >C(N^\zeta\|b\|_2+N^{2\zeta}\|b\|_\infty)\right\}
                                           \le2e^{-N^{2\zeta}} .
\]
Indeed the log moment generating function is at most
$C't^2\|b\|_2^2$ for $|t|\|b\|_\infty\le1/4$ by the normal
square formula. Use both signs of $t$ with magnitude the smaller
of $N^\zeta/\|b\|_2$ and $1/(4\|b\|_\infty)$ if $b\ne0$.
For the eigenvalues of $R_l(C_0)^{-1}$, \eqref{mx:trace} bounds
the norms by $C\sqrt{N/\delta_l}$ and $C\delta_l^{-2}$. Divide by
$\|g\|^2=N+O(N^{1/2+\zeta})$ and use $N\delta_l^3\gtrsim N^{1-3\kappa}$.
More explicitly, dividing the absolute error from one by
$\delta_l$ gives an upper bound of order
\[
       \frac{N^\zeta}{\sqrt{N\delta_l^3}}
       +\frac{N^{2\zeta}}{N\delta_l^3}
                        =O(N^{-(1-3\kappa)/3}).
\]
Use the same mesh as above and the derivative bound $O(\delta_l^{-4})$
for the inverse. For two columns apply the result also to their
normalized sum, conditioning first on the frame.

Put $C=C_0+U\Theta U^\top$, where $\Theta$ is diagonal with
entries $x_i\in[0,1-d_*]$. On this event the matrix determinant
identity $\det(I+AB)=\det(I+BA)$, obtained by eliminating
either off-diagonal block of
$\left(\begin{smallmatrix}I&A\\-B&I\end{smallmatrix}\right)$,
gives simultaneously in $l$ and the $x_i$
\begin{align}
 \frac{\det R_l(C)}{\det R_l(C_0)}
 &=\det\big(I-l\Theta^{1/2}U^\top R_l(C_0)^{-1}
                                    U\Theta^{1/2}\big)\notag\\
 &=\prod_i(1-lx_i)\,(1+O(N^{-c})).                     \label{mx:det}
\end{align}
The small determinant differs from that of $I-l\Theta$ by
the stated relative amount since $1-lx_i\ge \delta_l$ and
\eqref{mx:frame} bounds the matrix perturbation by $O(N^{-c}\delta_l)$.
This also proves positivity of $R_l(C)$ by continuity as
$\Theta$ increases from zero. At $l=1-d_*/4$ we deduce
$\lambda_{\max}(C)<2+d_*^2/10$ since $l+1/l=2+(1-l)^2/l$.
The lower edge follows by $C\succeq C_0$ and the unshifted
estimate for $-C_0$.

For the original range $0\le l\le1-d_*$ the bottom eigenvalue
of $R_l(\pm C)$ is therefore at least $9\delta_l^2/10$. Changing
$C_0$ to $C$ changes each half-line eigenvalue count by at most
two, by intersecting a subspace in the eigenvalue variational
principle with the kernel of the perturbation. Hence the traces
of the first two inverse powers for either sign change by
$O(\delta_l^{-2})$ and $O(\delta_l^{-4})$ respectively, by integrating the
counts for these monotone functions of an eigenvalue.
This proves \eqref{mx:trace} for $\pm C$ in the original range.
For $d_*^2\le a\le1/4$ apply the second trace bound at
$l=1-\sqrt a$ to both signs. Each eigenvalue at least $2-a$
of the corresponding signed matrix contributes at least
$(2a)^{-2}$ to a trace bounded by $CN/\sqrt a$. For $a\ge1/4$
the count bound is immediate. This proves \eqref{eq:edge}.

\subsection{A spherical integral}

Consider any deterministic $C$ satisfying \eqref{mx:trace}
for $0\le l\le1-d_*$. Let $f_l$ be the density of the squared
length of a centered Gaussian of covariance $R_l(C)^{-1}$.
Polar integration at squared radius $N$ gives
\begin{equation}\label{mx:polar}
 \lambda_l(H^{-1}(C))
 =e^{-Nl^2/4}\E_u e^{(Nl/2)u^\top C u}
 = e^{Nl^2/4}\det R_l(C)^{-1/2}\,\frac{f_l(N)}{f_0(N)} .
\end{equation}
The mean of the squared length differs from $N$ by
$O(N^{-c}\sqrt{N/\delta_l})$, and its variance is
$2N(1+O(N^{-c}))/(1-l^2)$, by \eqref{mx:trace}.
The largest covariance eigenvalue divided by the square root
of the sum of their squares is $O((N\delta_l^3)^{-1/2})$.

Here is the needed density approximation. If $\sum_j a_j^2=1$
and $\theta=\max|a_j|$ is small, the density of
$\sum_j a_j(g_j^2-1)/\sqrt2$ for independent standard normals
differs uniformly from the standard normal density by $O(\theta)$.
The characteristic function has modulus
\[
  \prod_j(1+2t^2a_j^2)^{-1/4}
               \le(1+2t^2\theta^2)^{-1/(4\theta^2)}
\]
by concavity of $\log(1+2t^2x)$ in $x$. For $|t|\le\theta^{-1/4}$
the log characteristic function, taken continuously from zero,
is $-t^2/2+O(\theta|t|^3)$ by expansion of the logarithm of
$\prod_j e^{-\mathrm i t a_j/\sqrt2}(1-\mathrm i\sqrt2 t a_j)^{-1/2}$.
The integrated absolute error against the normal characteristic
function on this interval is $O(\theta)$ by the Gaussian factor.
For $\theta^2\le1/32$ the modulus bound is at most
$(1+t^2/16)^{-8}$ by monotonicity in $\theta$, so the omitted
tails cost $o(\theta)$. Fourier inversion gives the claim.
Equivalently, first convolve with a centered Gaussian of variance
tending to zero and use its Fourier integral, passing to the
limit by the integrable bound.

Applying the approximation after centering and scaling gives
$f_l(N)/f_0(N)=\sqrt{1-l^2}(1+O(N^{-c}))$.
Equation~\eqref{mx:polar} proves \eqref{eq:saddle} for all
the matrices considered above. Indeed the standardized centering
error is $O(N^\zeta/\sqrt{N\delta_l^3})$ and the relative variance
error is $O(N^\zeta/(N\delta_l^3))$, so the exponent
$(1-3\kappa)/3$ suffices. Taking the difference for
$C_0+xuu^\top$ and $C_0$, and using \eqref{mx:det}, gives
\eqref{eq:onespike}.

\subsection{Gaussian comparison by small changes of strength}

We complete Proposition~\ref{mx:main}. For $0\le t\le\kappa\log N$
write $s(t)=1-e^{-t}$ and
\[
 L_t(g)=\vlog_{s(t)}(g),\qquad
 X_t=L_t(G),\qquad W_t=G+s(t)V(u),\qquad
 \mathcal K(t,r)=K(s(t),s(r)).
\]
The covariance kernel $\mathcal K$ is positive semidefinite
by the power series of $-\log(1-x)$. Its first derivatives
are bounded by $1/2$ in absolute value. Its mixed derivative
is $e^{-t-r}/(2(1-s(t)s(r))^2)\le1/2$.
By \eqref{eq:onespike}, for some $\omega=N^{-c}$,
\[
          L_t(W_r)=X_t+\mathcal K(t,r)+O(\omega)
\]
with overwhelming probability. The error is also $O(\omega)$
in expectation of absolute value, since
$|L_t(g)|\le C(\sqrt N\|g\|+N)$ gives polynomial bounds for
all fixed moments.

Denote expectation in the law of $W_a$ by $\E_a$.
For $0\le a<r\le\kappa\log N$ with $\delta=r-a\le1$,
let $B=L_r-L_a$, so $e^B$ is the density ratio of the
laws at $r$ and $a$. Jensen's inequality gives
$-\E_a B,\E_r B\ge0$. Hence
\begin{align*}
  |\E_a B|+|\E_r B|
   &=\mathcal K(r,r)+\mathcal K(a,a)-2\mathcal K(r,a)
                                                +O(\omega)\\
   &=O(\delta^2+\omega)
\end{align*}
by integration of the mixed derivative. Consequently
\begin{align*}
 \E X_r-\E X_a
    &=-\mathcal K(r,a)+\mathcal K(a,a)+O(\delta^2+\omega)\\
    &=-\tfrac12(\mathcal K(r,r)-\mathcal K(a,a))+O(\delta^2+\omega).
\end{align*}
Sum on a partition from zero to $t$ with mesh at most
$\sqrt\omega$ and at most $1+t/\sqrt\omega$ pieces.
For some $c'>0$ this gives
\begin{equation}\label{mx:mean}
                \E X_t=-\mathcal K(t,t)/2+O(N^{-c'}).
\end{equation}

Now take an arbitrary finite list of times $t_i$ in this range,
with $\sum_i|\alpha_i|$ bounded by a fixed constant, and put
\[
 Z=\sum_i\alpha_i(X_{t_i}-\E X_{t_i}),\qquad
 \sigma^2=\sum_{i,j}\alpha_i\alpha_j\mathcal K(t_i,t_j).
\]
For a smooth function $F$ with $\|F\|_{C^2}\le1$ put
\begin{align*}
 H_a(g)&=F\left(\sum_i\alpha_i
              (L_{t_i}(g)-\mathcal K(t_i,a)-\E X_{t_i})\right),\\
 R&=\sum_i\alpha_i(\mathcal K(t_i,r)-\mathcal K(t_i,a)).
\end{align*}
On the coupling event $H_a(W_a)=F(Z)+O(\omega)$ and
$H_a(W_r)=F(Z+R)+O(\omega)$. Since $|R|\lesssim\delta$,
\[
      \E_r H_a-\E_a H_a=R\,\E F'(Z)+O(\delta^2+\omega).
\]
On the other hand the difference is
$\E_a[BH_a]+O(\delta^2+\omega)$, because $e^B-1-B\ge0$
has expectation $-\E_a B$ under the law at $a$.
For the same reason, writing $B=(e^B-1)-(e^B-1-B)$ gives
$\E_a|B|\le\E_a|e^B-1|-\E_a B\le2-\E_a B$.
Thus replacing $H_a(W_a)$ by $F(Z)$ in the product with
$B(W_a)$ costs $O(\omega)$ in expectation, using the moment
bounds also on the exceptional set. The change of strength
formula and $|\E_a B|=O(\delta^2+\omega)$ let us replace
$B(W_a)$ by $X_r-\E X_r-X_a+\E X_a$ at cost
$O(\delta^2+\omega)$ in $L^1$. This proves
\[
 \E[(X_r-\E X_r-X_a+\E X_a)F(Z)]
                         =R\,\E F'(Z)+O(\delta^2+\omega).
\]
Sum from zero to each $t_i$ by the same partition rule as
before, multiply by $\alpha_i$ and add. By homogeneity we obtain
\[
    |\E[Z F(Z)-\sigma^2 F'(Z)]|\lesssim N^{-c'}\|F\|_{C^2}.
\]
For a bounded smooth test $f$ with bounded first three derivatives,
take a standard normal $Z_0$ and use
\[
 F(x)=\int_0^1\E f'(zx+\sqrt{1-z^2}\,\sigma Z_0)\dd z .
\]
Then $\|F\|_{C^2}\le\|f\|_{C^3}$. Differentiating the
corresponding expectation of $f$ in $z$ and integrating by
parts in $Z_0$ gives
$xF(x)-\sigma^2F'(x)=f(x)-\E f(\sigma Z_0)$, also when
$\sigma=0$. Apply the bound for $F$ and then use \eqref{mx:mean}
to translate the test, at additional cost $O(N^{-c'}\|f\|_{C^3})$.
This proves the Gaussian comparison.

\subsection{Two spikes for the pulse blocks}

For $N=n_0$ and $0\le x,y,l\le a_r$ put
$A(x,y)=\E_0\lambda_x\lambda_y$.

\begin{lem}\label{le:double}
Uniformly in these parameters,
\begin{equation}\label{eq:second}
       A(x,y)=(1-xy)^{-1/2}
                  \left(1+O\left(\frac1{n_0(1-xy)^2}\right)\right).
\end{equation}
For each $x,y$, under the law of density
$\lambda_x\lambda_y/A(x,y)$ the matrix input $G'$ can be
coupled with a standard Gaussian $G$ so that, with overwhelming
probability, simultaneously in $l$,
\begin{equation}\label{eq:twospike}
       \vlog_l(G')=\vlog_l(G)+K(l,x)+K(l,y)+O(n_0^{-c}).
\end{equation}
\end{lem}

\begin{proof}
Complete the square. For independent uniform unit vectors
$u,w$ we get $A(x,y)=\E\exp(n_0 xy(u\cdot w)^2/2)$.
The $2k$th moment of $u\cdot w$ is
\[
  \frac{1\cdot3\cdots(2k-1)}
       {n_0(n_0+2)\cdots(n_0+2k-2)}
\]
by writing a standard Gaussian as its independent length
and direction and comparing the moments of its first coordinate
and length. Thus the series for $A$ is obtained from that for
$(1-xy)^{-1/2}$ by multiplying the term of degree $k$ in $xy$
by $\prod_{i=0}^{k-1}(1+2i/n_0)^{-1}$. This factor is between
$1-k(k-1)/n_0$ and one since the deficit of a product of
numbers in $[0,1]$ is at most the sum of their deficits.
Two differentiations of the series give \eqref{eq:second}.

Under the new law take $G'=G+xV(u)+yV(w)$ where the two
directions are reweighted by $\exp(n_0 xy(u\cdot w)^2/2)$ and
are independent of $G$. Write $d'=1-xy\ge2e^{-r}$. Replacing
$xy$ in the exponential by $xy+d'/2$ increases its expectation
by a bounded factor by the series bounds, since
$n_0(d')^2\to\infty$ uniformly. Hence for every small fixed
$\delta>0$,
\[
       \Prob\{|u\cdot w|>n_0^\delta/\sqrt{n_0d'}\}
                  \lesssim e^{-n_0^{2\delta}/4}.
\]
The eigenvalues of the added matrix on the span of $u,w$
differ from $x,y$, after ordering, by at most $|u\cdot w|$.
Indeed use the two by two Gram matrix with off-diagonal entry
$\sqrt{xy}\,u\cdot w$. For $0<\delta<\eps/(4(3+\eps))$ the
difference is $O(n_0^{-c} e^{-r})$ off the exceptional set,
since $n_0e^{-3r}\ge e^{\eps\rho T}$. The two new strengths
are then below $1-d_*$ because $1-a_r\ge e^{-r}$ and
$d_*=o(e^{-\rho T})$.

Condition on the two directions and choose an orthonormal
eigenframe of the perturbation in their span. Since $G$ remains
standard Gaussian, \eqref{mx:det} and \eqref{eq:saddle} give
\eqref{eq:twospike} first with the two new strengths in place of
$x,y$. Replacing them by $x,y$ costs $O(n_0^{-c})$ since
$1-l\ge e^{-r}$ and $|\partial_2 K(l,z)|\le1/(2(1-l))$ for
$0\le z\le1$.
\end{proof}

A consequence for every fixed $\beta>0$ is
\begin{equation}\label{eq:tail}
   \frac{\E_0[\lambda_x\lambda_y
        \one_{\{\vlog_l>(3/4+\beta/2)r\}}]}{A(x,y)}
                                         =O(e^{-cT}).
\end{equation}
Indeed writing $h'=-\log(1-l)\le r$, the Gaussian comparison
mean after \eqref{eq:twospike} is at most
$-h'/4+h'+O(1)$ and the variance is $O(T)$.
Use a smooth upper cutoff of transition length one, the
Gaussian upper tail and $r\ge\eta T$. This argument also
allows one or both of $x,y$ to be zero.

\section{A Gaussian comparison for the pulse blocks}\label{sec:field}
Use the experiment with positive orientation.
For the other orientation apply the formulas to the input
multiplied by $-1$. At an address $a$ in stratum $r$ denote
the matrix vector by $g_a$ and set
\[
 z_{aj}=p_r(\lambda_{a_r s_j}(g_a)-1),\qquad
 W_j^{\rm p}=\sum_a\log(1+z_{aj}),\qquad
 C_{jl}=\sum_a\E_0 z_{aj}z_{al}.
\]
Thus $W_j^{\rm p}$ is the pulse part of the matrix log likelihood.
The address sum runs over all strata, and
\[
        C_{jl}=\sum_r N_rp_r^2(A(a_r s_j,a_r s_l)-1).
\]
The matrix $C$ is positive semidefinite and
$\sum_a\E_0|z_{aj}z_{al}|\lesssim T$ by \eqref{eq:second}.

\begin{prop}\label{pr:pulse}
Under $P_k^+$, $k\in\idx$, the field $(W_j^{\rm p})_{j\in\idx}$
has a Gaussian comparison with mean $C_{jk}-C_{jj}/2$ and
covariance $C$. The error for smooth tests as in
Section~\ref{sec:matrix} is $O(e^{-cT})\|f\|_{C^3}$,
uniformly in $k$. Also, for some $c>0$,
\[
       \max_{a,j}|z_{aj}|\le e^{-cT}
\]
except on a set of probability $O(e^{-cT})$.
\end{prop}

\begin{proof}
Under $P_k^+$ the matrix inputs at the addresses are independent
with respective densities $1+z_{ak}$ relative to their base laws.
For $\delta=e^{-c_1T}$ with small fixed $c_1>0$ let
$E_a=\{\max_j|z_{aj}|>\delta\}$ and
$z'_{aj}=z_{aj}\one_{E_a^c}$. If $c_1<\beta\eta/4$ the
exception $E_a$ requires the tail in \eqref{eq:tail} for
some grid strength in that block. Consequently
\begin{equation}\label{eq:bad}
        \sum_a \E_0|z_{aj}z_{al}|\one_{E_a}=O(e^{-c_2 T})
\end{equation}
uniformly in $j,l$, for a $c_2>0$ independent of further decreases
in $c_1$. Indeed bound $|z_{aj}|$ by $p_r(1+\lambda_{a_r s_j})$,
use \eqref{eq:tail} also with either or both of $x,y$ zero
and sum over grid strengths. Here
$N_rp_r^2 e^{r/2}\lesssim\Delta$. Choose $2c_1<c_2$.
On $E_a$ use $1\le\delta^{-2}\sum_l z_{al}^2$ and
$|z_{aj}|\le\delta^{-1}\sum_l |z_{aj} z_{al}|$.
These bounds prove that the sum of exceptional probabilities
is exponentially small under either the base law or $P_k^+$.
They also show $\sum_a|\E_0 z'_{aj}|=O(e^{-cT})$ using
$\E_0 z_{aj}=0$.

Write $\E_k$ for expectation under $P_k^+$. It follows that
\begin{align}
  \sum_a\E_k z'_{aj}&=C_{jk}+O(e^{-cT}),&
  \sum_a|\E_k z'_{aj}|&=O(T),\notag\\
  \sum_a\E_k z'_{aj} z'_{al}&=C_{jl}+O(e^{-cT}),&
  \sum_a\Cov_k(z'_{aj},z'_{al})&=C_{jl}+O(e^{-cT}).
                                                        \label{eq:mom}
\end{align}
Indeed in the second moments the extra factor $z_{ak}$ on
$E_a^c$ costs $O(\delta T)$. The products of means also cost
$O(\delta T)$ since each mean has magnitude at most $\delta$.
The sum of variances of $(z'_{aj})^2$ is $O(\delta^2T)$.
Thus by Chebyshev and the Taylor formula, simultaneously in $j$,
\begin{equation}\label{eq:linearize}
             W_j^{\rm p}=\sum_a z'_{aj}-C_{jj}/2+O(e^{-cT})
\end{equation}
except with exponentially small probability. The cubic remainder
is bounded by $C\delta\sum_a(z'_{aj})^2$ on the common good event.

For any scalar combination with bounded sum of absolute coefficients, replace each independent
summand of the linear sum by a Gaussian of the same mean and
variance. Taylor expansion through second order bounds the
error by $C\|f\|_{C^3}$ times the sum of the third absolute
centered moments of the old and new summands. This sum is
$O(\delta T)$, by boundedness of each old summand by $C\delta$
and the bound $O(T)$ on total variance. Apply \eqref{eq:mom}
and couple scalar Gaussians using the same standard normal,
using $|\sqrt{x}-\sqrt{y}|\le\sqrt{|x-y|}$ for their variances.
Together with \eqref{eq:linearize} this proves the proposition.
\end{proof}

\subsection{The covariance}
Uniformly for $j,l\in\idx$,
\begin{equation}\label{eq:Cint}
 C_{jl}=v\int_{\eta T}^{\rho T}
      \left(1+\tfrac12(e^{-t_j}+e^{-t_l})e^r\right)^{-1/2}
                     \dd r+O(\Delta+e^{-cT}).
\end{equation}
In fact \eqref{eq:second} has exponentially small relative error.
In its leading term replace $1-a_r^2s_js_l$ by
$2e^{-r}+e^{-t_j}+e^{-t_l}$, also with exponentially small
relative error. The effects of the floor in $N_r$ and of
subtracting one inside the sum for $C_{jl}$ are
$O(\sum_r (p_r^2e^{r/2}+\Delta e^{-r/2}))=O(e^{-cT})$.
Use monotonicity to compare the resulting sum with the integral.

For early $j,l$ the integral without $v$ is
\[
         \log\frac2{e^{-t_j}+e^{-t_l}}-\eta T+C_0+o(1),
    \qquad
 C_0=\int_{\RR}\left((1+e^x)^{-1/2}-\one_{\{x<0\}}\right)\dd x .
\]
Indeed shift the variable by the logarithm in the first term.
Both integration endpoints are then separated from zero by
at least $\eta T$, on opposite sides. In particular
\begin{equation}\label{eq:increment}
 C_{jj}+C_{ll}-2C_{jl}
       = 2v\log\cosh((t_j-t_l)/2)+o(1)
                              \qquad(j,l\in\idx_1).
\end{equation}
For late $j,l$ each $C_{jl}=v(\rho-\eta)T+o(1)$.
We also use, for all $j,k$,
\begin{equation}\label{eq:point}
   C_{jk}\le C_{jj}+O(1),\qquad C_{jj}\le v\min(t_j,\rho T)+O(1).
\end{equation}
For the first estimate the transition in \eqref{eq:Cint} can
move to the right from that in $C_{jj}$ by at most $\log 2$.

\section{Reducing the number of comparisons}\label{sec:screen}
The number of addresses in a stratum is of order
$\Delta e^{(1+2\beta)r}$. The precision needed later depends on
how many addresses are tested at once.
We introduce an auxiliary statistic whose contributions can
be located by first comparing log likelihoods at two nearby
strengths. Only the addresses retained at one step will be
needed for the next, more precise comparison.

Fix a large integer $J$, to be specified independently of $\beta$.
For an early grid index $j$ and a stratum $r$ write
\[
       y=-\log(1-a_r s_j),\quad y_i=iy/J,\quad
       x_i=1-e^{-y_i}\quad(0\le i\le J).
\]
Here $y\le r$ and $x_J=a_r s_j$. Use the pair $(j,r)$
only when $y\ge (1-\beta)r$, calling such a pair retained.
In a block of this stratum set
\[
       X_i=\vlog_{x_i}(g),\qquad
       B_i=X_J-X_i,\qquad u_i=\tfrac34(y-y_i)-\beta r .
\]
These variables are local to this pair and address, and $X_0=0$.
Let $\chi$ equal one on $[0,\infty)$, zero on $(-\infty,-1]$
and be linear in between. Define
\begin{align}
    \psi_{aj}&=e^{X_J}\prod_{0\le i<J}\chi(B_i-u_i)
                          &&\text{on a retained pair},\notag\\
    \psi_{aj}&=0          &&\text{otherwise},\notag\\
    Z_j^{\rm p}&=\sum_a p_r(\psi_{aj}-\E_0\psi_{aj})-C_{jj}/2 .
                                                        \label{eq:screen}
\end{align}
In a sum over $a$, $r$ is the stratum of that address.
At step $i$ call an address eligible if $B_i>u_i-3$.
Every address is eligible at $J$.

\begin{lem}\label{le:screen}
Uniformly in $k\in\idx$, with probability $1-o(1)$ under
$P_k^+$, we have
\begin{align}
       &|W_j^{\rm p}-Z_j^{\rm p}|\le T^{-3}
                                        &&(j\in\idx_1),\label{eq:scoreerror}\\
       &\#\{a\text{ in stratum }r:B_i>u_i-3\}
              \le e^{y_i+10\beta r}
                     &&(0\le i\le J)\label{eq:screencount}
\end{align}
for every retained pair in the second line.
\end{lem}

\begin{proof}
First consider the law with density
$\lambda_{x_J}^2/A(x_J,x_J)$ on the matrix of a retained
address. By Lemma~\ref{le:double} and the Gaussian comparison,
$B_i$ has comparison mean $\tfrac34(y-y_i)+O(1)$ and
variance $O(T)$. Indeed $K(x_i,x_J)=y_i/2+O(1)$ and
$K(x_i,x_i)=y_i/2+O(1)$, including $i=0$.
Consequently $B_i\ge u_i$ simultaneously for $0\le i<J$
except with probability $O(e^{-cT})$. On an omitted pair,
$e^{y/2}<e^{(1-\beta)r/2}$. It follows in both cases by
\eqref{eq:pulse} and \eqref{eq:second} that for
$D_{aj}=p_r(e^{X_J}-\psi_{aj})$,
\begin{equation}\label{eq:screensecond}
             \sum_a\E_0 D_{aj}^2=O(e^{-cT}).
\end{equation}

We next transfer this estimate to a planting. In the notation of
Proposition~\ref{pr:pulse} put $D'_{aj}=D_{aj}\one_{E_a^c}$.
The sum of the base expectations removed is exponentially small
by Cauchy--Schwarz, \eqref{eq:screensecond} and
$\sum_a\Prob_0(E_a)=O(e^{-cT})$. The change of the remaining
summed expectations under planting is bounded by
\[
    \Big(\sum_a\E_0 z_{ak}^2 \sum_a\E_0 D_{aj}^2\Big)^{1/2}
                                              =O(e^{-cT}) .
\]
The sum of the new variances is at most twice the left side of
\eqref{eq:screensecond} since $|z_{ak}|\le\delta$ on $E_a^c$.
Independence and Chebyshev now give \eqref{eq:scoreerror}
by \eqref{eq:linearize}, since $\sum_a\Prob_k(E_a)=O(e^{-cT})$.
In detail, on $\bigcap_a E_a^c$ the difference between the
linearized expression and $Z_j^{\rm p}$ equals
$\sum_a(D'_{aj}-\E_0D_{aj})$. This explains the base centering
in \eqref{eq:screen}.

\paragraph{A clipped reciprocal moment.}
The count bound requires a tail on a smaller probability scale
than the absolute error of a normal approximation.
For one $i$ write $X=X_i$ under the base law and $K_i=K(x_i,x_i)$.
For $m=1,2$ and each fixed $C>0$,
\begin{equation}\label{eq:clip}
   \E_0[e^{-mX}\one_{\{|X|\le Cr\}}]
      \le e^{m(K_i+o(1))}
             \E_0[e^{-(m-1)X}\one_{\{|X|\le(C+2)r\}}]
                   +O_A(e^{-AT})
\end{equation}
for arbitrary fixed $A$. Here $K_i\le r/2$ and $r\le T$. On the coupling in \eqref{eq:onespike}
the value under planting at $x_i$ differs from $X+K_i$ by
$o(1)$ with overwhelming probability. Thus we may replace
$X$ in the left exponential by the planted value minus $K_i$
with the indicated slack and enlarge the clipping interval.
The exceptional expense is bounded by $e^{mCr}$ times an
overwhelmingly small probability. Change from the planted
law back to the base law using density $e^X$. This proves
\eqref{eq:clip}, giving $O(e^{3K_i})$ on the left for $m=2$.

For a sufficiently large fixed $C$, we may require
$|X_i|\le Cr$ at all the indicated addresses and strength
levels at a cost $o(1)$ under $P_k^+$. Under the base law
the upper tail follows from $\E_0 e^{X_i}=1$. For the lower
tail, on the same coupling, $X_i<-Cr$ implies a planted
value below $-Cr+K_i+1$, so
\[
       \Prob_0\{X_i<-Cr\}\le e^{-Cr+K_i+1}+O_A(e^{-AT}).
\]
Apply these two bounds with room for an additional shift of
at most $r/2+1$ by \eqref{eq:onespike} in each active block.
This suffices for the union since $N_r\lesssim e^{(1+2\beta)r}$,
$r\ge\eta T$ and there are polynomially many choices
of stratum, score and level.

Under the double tilt used at the start of the proof, $X_i$
is shifted by $2K(x_i,x_J)$ up to exponentially small error
on the coupling. Apply \eqref{eq:clip} with enlarged clipping
constant and use \eqref{eq:second}. We get
\begin{align*}
       \E_0[e^{2B_i}\one_{\{|X_i|\le Cr\}}]
        &\lesssim e^{y/2-4K(x_i,x_J)+3K_i}
                  \lesssim e^{(y-y_i)/2}.
\end{align*}
Clipping again absorbs every exceptional term. Markov bounds
the base probability of eligibility with this clip by
$C' e^{-(y-y_i)+2\beta r}$. The expected clipped count in
the stratum is at most $C'e^{y_i+5\beta r}$ using
$y\ge(1-\beta)r$. If this base expectation is $m_i$, the
planted one is bounded by
\[
             m_i+\sqrt{m_i N_r p_r^2 A(a_r s_k,a_r s_k)}
                            \lesssim m_i+\sqrt{m_i},
\]
by Cauchy--Schwarz at one address. Markov and a union bound
give \eqref{eq:screencount} after removing the clips on the
stated common good event. At $i=J$ the bound holds directly
from $N_r$.
\end{proof}

\section{Disjoint sets of observations}\label{sec:sets}
In this section all matrix log likelihoods in a set of sign
$\xi$ are evaluated on the matrix coordinates multiplied by
$\xi$. Use $L_j^0$ for the sum of the eight core log likelihoods
at $s_j$, and $L_j^a$ for $\vlog_{s_j}$ in address $a$ of
the last group. We keep the notation $W_j^{\rm p}$ for the
pulse log likelihood in the same sign. At a point $w$ with
scalar coordinate $z$ independence of the blocks gives
\begin{equation}\label{eq:factorize}
 \Lambda_{s_j}^\xi(w)=
  \exp\big(L_j^0+W_j^{\rm p}+\xi s_jp_*z-s_j^2p_*^2/2\big)
        \frac1M\sum_{a=1}^M e^{L_j^a}.
\end{equation}
For deciding which index wins we can use different subsets
of the terms in \eqref{eq:factorize}. The full density
will enter only through the caps and the final integration.

\begin{prop}\label{pr:sets}
There are disjoint compact sets $A_j^\xi$, $j\in\idx$,
$\xi\in\suc$, satisfying, uniformly,
\begin{equation}\label{eq:setprob}
 P_j^\xi(A_j^\xi)\ge
      \begin{cases}
           p_b(h)-o(1),&j\in\idx_1,\\
           p_9(h)-o(1),&j\in\idx_2 .
      \end{cases}
\end{equation}
At late indices the sets split into disjoint compact subsets
indexed by an address $a$ of the last group. At each point of
$A_j^\xi$ require the following comparisons, in each case
with winning margin at least $1/T$.
\begin{enumerate}
  \item For a competitor $l$ in the other interval, $L_j^0$
        beats $L_l^0$.
  \item If $j,l$ are distinct and early, $L_j^0+W_j^{\rm p}$
        beats $L_l^0+W_l^{\rm p}$.
  \item If $j,l$ are distinct and late, $L_j^0+L_j^a$ beats
        $L_l^0+L_l^a$ for the specified address.
        At every late point of address $a$ require also
\begin{equation}\label{eq:address}
       L_j^a\ge t_j/4-\gamma T/10,\qquad
       L_l^{a'}\le \rho T/4+\gamma T/10
                       \quad(a'\ne a,\ l\in\idx).
\end{equation}
\end{enumerate}
On the union $\cW$ of the sets, with $z$ the final coordinate,
\begin{align}
    &\|w\|\le e^{2D},\qquad p_*/3\le \xi z\le 5p_*/4,
                        && w\in A_j^\xi,\label{eq:marker}\\
    &\mix_{s_l}(w)\le e^{F(t_l)+\gamma T}\quad(l\in\idx),
    \qquad \sup_{0\le s\le1}\mix_s(w)\le e^{F(T)+\gamma T}.
                                                \label{eq:caps}
\end{align}
In either orientation all individual log likelihoods of the last
group at grid strengths are at most $2T$. Require
\eqref{eq:edge}--\eqref{eq:saddle} with uniform constants
on every block in both orientations and for the full range
$0\le l\le1-d_*$ appropriate to that block. In particular this
includes every grid strength in every last-group matrix, even
on early sets. For the sign of each set require
\eqref{eq:scoreerror}--\eqref{eq:screencount} and
$p_r\lambda_{a_r s_l}(g_a)\le1$ in every pulse block at every
grid strength.
\end{prop}

\begin{proof}
Work under $P_j^\xi$.
In the orientation of the set we have the positive planting.
Condition also on the actual last address $a$. The comparisons
with every other time will be analyzed under this law.

\paragraph{Probabilities of winning.}
For the core alone the variance in its Gaussian comparison
for an increment is
\[
     4\log\frac{(1-s_j s_l)^2}{(1-s_j^2)(1-s_l^2)}
       =\cV_8(t_j-t_l)+o(1)
\]
uniformly by $t_j,t_l\ge2\eta T$. Under planting at $j$ the
comparison mean of $L_l^0-L_j^0$ is minus half that variance,
by \eqref{eq:onespike}. The late comparison adds one independent
block with the same shift calculation. The early comparison
adds an independent pulse field whose increments have the
same relation between mean and variance by
Proposition~\ref{pr:pulse}. Its contribution to the variance
is \eqref{eq:increment}. Thus for the within-interval
comparisons, the comparison variances for differences between
any two competitors equal
\[
             \cV_{b'}(t_l-t_i)+o(1),\qquad
             b'=b\ \text{or}\ 9 ,
\]
respectively for early or late. All smooth test errors for
bounded linear combinations of these scores are exponentially
small by independence, replacing the groups one by one.

For any fixed number of grid offsets from $j$ this gives joint
convergence of the competitor scores minus the planted score
to $\mathcal X_{b'}((l-j)h)-\cV_{b'}((l-j)h)/2$.
Polarize the three increment variances for each covariance.
Applying the comparison to the sine and cosine of each linear
combination gives convergence of characteristic functions.
For clarity, the coordinates are tight by smooth cutoffs at
large fixed levels. Add independent Gaussian noise of standard
deviation $\delta$ to each. The Gaussian Fourier formula and
dominated convergence now give uniform convergence of the
densities, hence convergence on bounded boxes and, by tightness,
on orthants. Bound the original probabilities from both sides
using the smoothed orthants with boundaries moved by
$\pm\sqrt\delta$, allowing for the probability that any added
noise exceeds $\sqrt\delta$ in magnitude. Let $\delta\downarrow0$.
There are no ties at a nonzero offset in this finite limit.
Missing competitors only help. Along any sequence of planted
indices one can pass to a subsequence with a fixed subset of
the finitely many offsets present. The vanishing winning margin
costs $o(1)$ in probability on each such subset. For large $|l-j|$
the chance of losing a comparison, including the margin,
is at most
\[
             C_h e^{-c_h |l-j|}+C_h e^{-cT}.
\]
Indeed the comparison variance is at least a positive constant
times $|l-j|$ there. Use a smooth upper cutoff with
unit transition length and the Gaussian tail. This works also
for comparisons using only the core, and $|l-j|\ge2\eta T/h$
between the intervals. Summing the tail bounds and then
increasing the number of retained offsets proves the stated
lower probabilities for winning, uniformly.

\paragraph{Identifying the address.}
The active last block has
$L_j^a\ge t_j/4-\gamma T/10$ except with probability $o(1)$ by
\eqref{eq:onespike} and the Gaussian comparison.
For the inactive ones the sum of their likelihoods divided by
$M$ has expectation at most one, in either orientation at every
grid strength. By Markov we can bound this normalized sum by
$e^{\gamma T/50}$ simultaneously with probability $1-o(1)$.
This gives \eqref{eq:address}. For the active one the upper
bounds $L_l^a\le t_l/4+\gamma T/50$ hold with the same probability
in the planted orientation since $K(s_l,s_j)\le t_l/2$.
For the opposite orientation the expectation of its likelihood
is at most one because the inner products of all possible
matrix shifts are nonnegative. These arguments give also the
individual bounds $2T$.
The gap between the two thresholds of \eqref{eq:address} is
at least $\eta T/8$ at late indices. Thus different addresses
give disjoint sets. For the probability of the union over
addresses we may average the lower bounds conditional on the
true address. No comparison of scores at different active
addresses is required.

\paragraph{The grid caps.}
Simultaneously under the same planting, with probability $1-o(1)$,
we have in the planted orientation
\begin{align*}
 L_l^0&\le 2t_l+\gamma T/50,\\
 W_l^{\rm p}&\le (v/2)\min(t_l,\rho T)+\gamma T/50,\\
 \log\left(M^{-1}\sum_a e^{L_l^a}\right)
       &\le(t_l-\rho T)_+/4+\gamma T/25.
\end{align*}
The first two follow from the same smooth tail comparison
with variance $O(T)$, using \eqref{eq:point} for the second.
The third follows by the active and inactive estimates.
The marker bound in \eqref{eq:marker} holds with probability
$1-o(1)$ by $p_*\to\infty$ and $s_j\to1$ uniformly.
Its log likelihood is then $O(p_*^2)=o(T)$.
The opposite full likelihood has expectation at most one
under the planting. Indeed for independent shifts $B,B'$ this
expectation is $\E\exp(-s_ls_j B\cdot B')\le1$ by nonnegative
inner products, including the marker. We obtain $\Lambda_{s_l}^{\pm}(w)\le e^{F(t_l)+\gamma T/4}$
at all grid points, with both signs in this display.

The norm restriction in \eqref{eq:marker} holds with probability
$1-o(1)$ by the second moment bound
$\E\|W+\xi s_jB\|^2\le m_0+e^D$ and \eqref{eq:dimensions}.
For the other requirements apply
Proposition~\ref{mx:main}, Proposition~\ref{pr:pulse}
and Lemma~\ref{le:screen}. In particular $p_r\lambda\le1$
follows from the bound on $|z|$ in Proposition~\ref{pr:pulse}.
Each dimension $n,n_0$ grows exponentially in $T$ and there
are at most exponentially many blocks, so the overwhelming
matrix estimates hold simultaneously by a union bound.

\paragraph{The remaining cap.}
We now average over the planted last address and work under
the marginal law $P_j^\xi$. For
$M_s=(\Lambda_s^++\Lambda_s^-)/2$ we claim
\[
       \Gamma\{\sup_{0\le s\le1}M_s>A\}\le 1/A
          \qquad(A>0).
\]
If $E$ is closed, convex and symmetric about zero, then
$\Gamma(E-sv)$ is nonincreasing for $s\ge0$ for every fixed
vector $v$. Indeed for nonempty $E$ the function
\[
    (x,s)\longmapsto
       \exp\{-k\,\mathrm{dist}(x,E)-\|x-sv\|^2/2\}
\]
is log-concave. Integrating a coordinate preserves log-concavity
here. To see this take the positive continuous integrable
sections $f,g$ at any two parameter points, and $h_0$ at their
convex combination with weights $1-t,t$. Write $A_1=\int f$,
$A_2=\int g$ and match the distribution functions of $f/A_1$
and $g/A_2$ by the increasing map $T_0$. Then
$T_0'=A_2f/(A_1g(T_0))$. Substitute $z=(1-t)x+tT_0(x)$,
use $z'\ge(T_0')^t$ and
$h_0(z)\ge f(x)^{1-t}g(T_0(x))^t$ to obtain
$\int h_0\ge A_1^{1-t}A_2^t$. The sections after integration
are still positive and continuous by Gaussian domination on
compact parameter sets. Iterate and let $k\to\infty$ by
dominated convergence. The integral is even in $s$, so its
log-concavity implies the claimed monotonicity.

On a finite increasing grid $r_i$ let $E_i$ require $M_{r_k}\le A$
through index $i$, with $E_0$ the whole space. These are
closed symmetric convex sets since $M_s$ averages positive
multiples of hyperbolic cosines of linear forms.
Thus $\int_{E_i} M_s\dd\Gamma$ is
nonincreasing in $s$ by the preceding argument applied to
each shift separately. Telescoping gives
$A\Gamma(E_{\rm last}^c)\le
  \sum_i\int_{E_{i-1}\setminus E_i}M_{r_i}\dd\Gamma\le1$.
Indeed the terms on each intermediate $E_i$ pair the next
integral with minus the current integral. Use continuity and
a countable dense set. Since $\mix_s\le2 M_s$,
the change of measure at $j$ now gives
\begin{align*}
 P_j^\xi\{\sup_s\mix_s>e^{F(T)+\gamma T}\}
 &\le P_j^\xi\{\Lambda_{s_j}^\xi>e^{F(t_j)+\gamma T/2}\}
       +2e^{F(t_j)+\gamma T/2-F(T)-\gamma T}\\
 &\le o(1)+2e^{-\gamma T/2}.
\end{align*}

The winning comparisons, the marker and \eqref{eq:address}
ensure disjointness, including for the two orientations.
All constraints are measurable. We can take compact subsets
by inner regularity, losing at most $o(1)$ in each total
probability, and partition the late sets by their separated
address requirements. This proves the proposition.
\end{proof}

\section{Linear comparisons}\label{sec:linear}
Fix $c\in A_j^\xi$. A linear comparison at $c$ evaluates
$U\cdot(w-c)$ for a vector $U$. All choices of vectors will
be made at $c$ and will work simultaneously for the relevant
$w$. In the following arguments $c$ denotes a point. Positive
error exponents will be denoted by $c_i$.

\subsection{One matrix}
Take a block of size $m'$ and times $0\le l<L$ with
$e^{-L}\ge d_*$. Use the sign $\xi$ of $c$ on the matrix
coordinates of both points. Let
\[
  H_c=H(\xi g(c)),\qquad E=H(\xi g(w))-H_c,\qquad
  D_h(C)=R_{s(h)}(C)/s(h),\qquad d_l=e^{-l}.
\]
Use $D_0^{-1}=0$. Denote the log likelihood contrast by
\[
  F_{l,L}(w)=\vlog_{s(L)}(\xi g(w))-\vlog_{s(l)}(\xi g(w)).
\]
We use the spectral restrictions of Proposition~\ref{pr:sets}
and the saddle estimate at both comparison strengths.

\begin{lem}\label{le:local}
There is a probability distribution on at most
$\exp(C(m')^2)$ vectors $U$ supported on the block and
the marker coordinate. Their marker coefficient is
$1/(2p_*)$, and the remaining norm is $o(1/p_*)$ uniformly. The law
depends on $c,l$ and the block, and works for all admissible $L$
with \eqref{eq:saddle} available at both times.
For $H_U=U\cdot(w-c)$,
\begin{equation}\label{eq:leak}
   \E e^{|H_U|}\one_{\{|H_U|>1.9\}}=O_A((m')^{-A})
                              \qquad(w\in\cW)
\end{equation}
for every fixed $A$. Put $J_c(w)=\E(1-e^{-|H_U|})$ and
$\delta=m'd_l J_c(w)$. If $\delta\le(\log m')^{-10}$ then
\begin{equation}\label{eq:test}
 |F_{l,L}(w)-F_{l,L}(c)|
       \lesssim (\log m')^{10}\delta+(m')^{-c_1}.
\end{equation}
The constants are uniform and the comparison works also
for $l=0$. The exponent $c_1>0$ depends only on the
matrix estimates.
\end{lem}

\begin{proof}
Write $U=r_0+\theta v_0$ with $\theta$ an independent fair
sign. The vector $r_0$ is zero except for the stated marker
coefficient. A matrix $M_0$ defines $v_0$ by duality, so that
\[
 x=v_0\cdot(w-c)=\tr(M_0^\top E),\qquad
 \|v_0\|\le\sqrt{2/m'}\|M_0\|_{\HS}.
\]
The bound follows by taking the symmetric part of $M_0$ and
using $\|H(g)\|_{\HS}=\sqrt{2/m'}\|g\|$.
Use either of the following two choices with equal probability.
Write $n'=m'$ and $l_0=\log n'$ for brevity.

\paragraph{Diagonal entries.}
In an eigenbasis $u_i$ of $H_c$ with eigenvalues $\mu_i$
put $g_i=(2-\mu_i)_+$. Choose $i$ with probabilities
proportional to
\[
        A_i=\frac{d_l^2}{(d_*^2+g_i)(d_l^2+g_i)}
\]
and take $M_0=u_i u_i^\top/24$ on the chosen eigendirection. Then
$|x|\le1/4$ by \eqref{eq:edge}. Also
$\sum_i A_i\lesssim n' d_l$ by grouping in bands
$a^2\le d_*^2+g_i<4a^2$ for $a=2^k d_*$, $k\ge0$ integer.
Indeed there are $O(n'a^3)$ indices in a band so its cost
is $O(n' a d_l^2/(d_l^2+a^2))$.

\paragraph{Pairs of bands.}
Choose uniformly an unordered pair of nonempty bands of
scales $a\le f$, allowing the same band twice. Let $P,R$
be the two projections, with ranks $k_1,k_2$ and bases
$e_i,F_j$. Start with independent
uniform signs $\varepsilon_{ij}$ and put
\[
 M_0=\omega\sum_{i,j}\varepsilon_{ij}e_i F_j^\top,\quad
 \omega=\frac1{n'd_l a f l_0^2}.
\]
By the band counts, uniformly for $d_*\le d_l\le1$,
\[
  \|M_0\|_{\HS}^2=\omega^2 k_1 k_2
             \lesssim af/(d_l^2 l_0^4)=o(n'/p_*^2).
\]
Here $p_*^2=O(\log\log n')$ and $a,f=O(1)$.
Counting the choices of bands, directions and signs gives the
support bound.

\paragraph{Leakage and detection.}
The standard deviation of the
linear sign sum $x$ in a band pair is
\[
    \sigma_x=\omega\|PER\|_{\HS}
       \lesssim\frac{\sqrt a}{\sqrt{n'}\,d_l f l_0^2}
       \lesssim (n')^{-(1-3\kappa)/2}
\]
by $\|E\|_{\op}\le5$. In fact $\E e^{t x}\le e^{t^2\sigma_x^2/2}$ by independence
and $\cosh v\le e^{v^2/2}$. The marker term has absolute value
at most $5/4$ by \eqref{eq:marker}. Thus leakage requires
$|x|>0.65$, impossible in the diagonal case. In the other case
the probability is at most $2\exp(-0.65^2/(2\sigma_x^2))$
when $\sigma_x>0$ by the exponential Markov bound.
Use Cauchy--Schwarz and $\E e^{2|x|}\le2e^{2\sigma_x^2}$ to
obtain \eqref{eq:leak}.

For either choice, averaging over $\theta$ gives
$J_c(w)\ge \frac12\E(1-e^{-|x|})$ since
$\max(|y+x|,|y-x|)\ge |x|$ for any real $y$.
Consequently the diagonal choice gives
\[
          \sum_i A_i |u_i^\top E u_i|\lesssim\delta .
\]
In a band pair the fourth moment of $x$ is at most $3\sigma_x^4$
by expanding and pairing the independent signs. Thus $|x|\ge\sigma_x/2$ with
probability at least $3/16$ by Cauchy--Schwarz,
since $\E[x^2\one_{\{|x|\ge\sigma_x/2\}}]\ge3\sigma_x^2/4$.
Each pair has
probability $\gtrsim l_0^{-2}$. It follows that
$\sigma_x\lesssim l_0^2 J_c(w)$, whence
$\|PER\|_{\HS}\lesssim af l_0^4\delta$.
For $h=l,L$ the inverse $D_h(H_c)^{-1}$ has norm
$O(a^{-2})$ on a band of scale $a$. Summing the squares over $O(l_0^2)$
ordered pairs and taking a square root gives
\[
       \|D_h(H_c)^{-1/2} E D_h(H_c)^{-1/2}\|_{\HS}
                          \lesssim l_0^5\delta .
\]
Under the stated smallness hypothesis, expanding the
log determinant (using $|\log(1-x)+x|\le2x^2$
for $|x|\le1/2$ on its perturbation eigenvalues) gives
\[
   \log\frac{\det R_{s(h)}(H_c+E)}{\det R_{s(h)}(H_c)}
     =-\tr(D_h(H_c)^{-1} E)+O(l_0^{10}\delta^2).
\]
The diagonal entries of $D_L(H_c)^{-1}-D_l(H_c)^{-1}$
are bounded in magnitude by $C A_i$. For $s(l)\ge1/2$
subtract the reciprocals with denominators
$2-\mu_i+(1-s)^2/s$. Their difference is at most $2d_l^2$
in magnitude, and their product is bounded below by a constant
times $(g_i+d_*^2)(g_i+d_l^2)$ by \eqref{eq:edge}.
For $s(l)<1/2$ the single bound
$C/(d_*^2+g_i)$ suffices since $d_l>1/2$.
This includes $l=0$. Subtract the expansions and use the
diagonal estimate and \eqref{eq:saddle} to obtain \eqref{eq:test}.
\end{proof}

\subsection{Combining the comparisons}
We can now fix the parameters of the comparisons. Choose
\[
  1/J<\tau/100,\qquad c_4=\min\{\tau/20,(1-3\kappa)/6\},
  \qquad 0<\beta<\min\{\eps/10,c_4/20\}.
\]
At a center $c\in A_j^\xi$, give equal probability
to the following groups, of which there are polynomially many
in $T$.
\begin{enumerate}
\item Use the marker alone with coefficient $1/(2p_*)$.
\item For each core matrix use Lemma~\ref{le:local}
with $l=t_j$. For a late center do the same in its specified
address of the last group. In each case all $L=t_k$, $k>j$,
are covered by the same choice.
\item Only for an early center, for each retained pair
of early grid index and stratum from Section~\ref{sec:screen},
and each $0\le i<J$, choose uniformly an address eligible at
$i+1$ at $c$. There use Lemma~\ref{le:local} with
$l=y_i,L=y_J$. If none is eligible use the marker alone.
\end{enumerate}
We now use $J_c(w)$ for the combined expectation of
$1-e^{-|H_U|}$. In a matrix used for a group comparison,
the corresponding local expectation is bounded by
$J_c(w)$ divided by the probability of selecting that matrix
in that group (including the probability of that group). This
is a finite law since all populations being sampled are finite.

\begin{lem}\label{le:combined}
With these choices, for large $T$,
\begin{equation}\label{eq:combined}
            J_c(w)\ge e^{\tau\rho T/30}\alpha_j,\qquad
                           w\in A_k^{\xi'},\quad k>j ,
\end{equation}
except possibly when the two points are late with different
addresses.
\end{lem}
\begin{proof}
Suppose \eqref{eq:combined} fails. The marker choice forces
$\xi'=\xi$ by \eqref{eq:marker}, since its probability is
at least an inverse polynomial. In the core and the specified
last address for a late center, the local $\delta$ of
Lemma~\ref{le:local} is at most
\[
          T^{C} n e^{-t_j} e^{\tau\rho T/30}\alpha_j
                                       \le e^{-\tau T/5}
\]
for large $T$ by \eqref{eq:alpha}. The respective log likelihood
contrasts between $j$ and $k$ therefore change by exponentially
little. This already contradicts the margin $1/T$ at both
points for a comparison across the intervals, or for a late
pair with the same address.

For an early pair consider any of the pulse comparisons
actually made at $c$. By \eqref{eq:screencount} the local
$\delta$ is at most
\[
      T^C n_0 e^{-y_i}
          e^{y_{i+1}+10\beta r} e^{\tau\rho T/30}\alpha_j
                                      \le e^{-\tau\rho T/5},
\]
since $y_{i+1}-y_i\le\rho T/J$ and $\beta<\eps/10$.
By \eqref{eq:test}, for every such comparison the absolute
change of $B_i$ is at most $e^{-c_4\rho T}$ for large $T$.
Here we can use $c_1=(1-3\kappa)/3$ in \eqref{eq:test} by
the proof of \eqref{eq:saddle}. In particular the choice of
$c_4$ uses no probability estimate that depends on $\beta$.

For each retained pair, if $\psi$ in \eqref{eq:screen} at
one of the endpoints is positive on a given address, then
every one of its contrasts $B_i$ is tested at $c$.
Indeed the $i=J-1$ comparison is automatic. Descend in $i$.
If $B_{i+1}$ has been controlled, its value at $c$ exceeds
$u_{i+1}-3$ since at the contributing endpoint it exceeds
$u_{i+1}-1$. This forces the comparison at $i$.
In particular the address is eligible at zero at $c$, and
there are at most $e^{10\beta r}$ such contributing addresses.
Since $B_0=X_J$, the individual change of $p_r\psi$ is at
most $(J+1)e^{-c_4\rho T}$ by the Lipschitz cutoffs and
$p_r e^{X_J}\le1$ at both ends. Thus each $Z^{\rm p}$
changes by $o(T^{-1})$ after summing over the addresses
and strata. The deterministic centers in \eqref{eq:screen}
cancel. By \eqref{eq:scoreerror} the same holds for
$W^{\rm p}$. This contradicts the early winning comparisons.
\end{proof}

\subsection{A change of late address}
At a late center with address $a$ use a further vector $b_c$
supported on its matrix coordinates. Define it by
\begin{equation}\label{eq:offset}
  A_c(w)=b_c\cdot(w-c)
      =\frac{10^6\alpha_j}{\eta T}\,
           \frac{s_j}{2}\tr(R_{s_j}(H_c)^{-1}E)
\end{equation}
with $H_c,E$ in that matrix. At an early center set $b_c=0$.
The inverse has operator norm $O(e^{2t_j})$ on the prescribed
spectral range. Using $\|H(g)\|_{\HS}=\sqrt{2/n}\|g\|$
and $H(V(u))=uu^\top$ gives
\[
       \|b_c\|+\sup_B |b_c\cdot B|
          \lesssim \frac{\alpha_j e^{2t_j}}{\eta T}
          =o(1/p_*).
\]
Along $H_c+uE$ write $R=R_{s_j}(H_c+uE)$.
For $0\le u\le1$ this is positive definite by convexity.
The second derivative of $-\tfrac12\log\det R$ is
$s_j^2\|R^{-1/2}ER^{-1/2}\|_{\HS}^2/2\ge0$.
The resulting tangent inequality and
\eqref{eq:saddle} at the two points imply
\begin{equation}\label{eq:convex}
 A_c(w)\le\frac{10^6\alpha_j}{\eta T}
                  (L_j^a(w)-L_j^a(c)+O(n^{-c_1})),
\end{equation}
where both log likelihoods use the sign of the center.
In particular $A_c(w)\le C_\eta\alpha_j$ on all of $\cW$.
If $w$ is later with the same sign and a different late
address, \eqref{eq:address} gives $A_c(w)\le-10^4\alpha_j$.
For the opposite sign the marker alone already gives
\eqref{eq:combined}.

\subsection{Two lists}
Independently of $U$ take a fair sign $\sigma$.
For each joint atom use the offset
$z_{\sigma,U}=\sigma H_U+A_c(w)$. List I uses one row
of offset zero, and one row of offset $z_{\sigma,U}$ for
each joint atom with multiplier $\Prob\{U\}/2$, where
$\Prob\{U\}$ denotes the mass of the specified vector.
List II has one row of offset two. Unspecified multipliers are one.
A row passes at input $x$ if $x$ plus its offset is nonnegative.
In either list the total passing weight is at most
\[
    \E_{\sigma,U}\!\left[\one_{\{x\ge-d_1\}}+\one_{\{x\ge-d_2\}}\right],
    \qquad d_1=\max(2,z_{\sigma,U}),\qquad
           d_2=\min(0,z_{\sigma,U}).
\]
Indeed for an individual atom the first possible pass
occurs at $-d_1$, and only list I can give two passes.
Integrate against $e^{-x}\dd x$. Denote the resulting bound by
\[
           I_c(w)=\E_{\sigma,U}(e^{d_1}+e^{d_2}),
                   \qquad I_0=e^2+1 .
\]
For large $T$ we have
\begin{equation}\label{eq:list}
     I_c(w)\le I_0+o(\alpha_j)\quad(w\in\cW),\qquad
     I_c(w)\le I_0-1000\alpha_j
                   \quad(w\in A_k^{\xi'},\ k>j).
\end{equation}
In fact \eqref{eq:leak} and $A_c(w)\le C_\eta\alpha_j$
give $\E e^{d_1}\le e^2+o(\alpha_j)$, since $d_1>2$
requires $|H_U|>1.9$. Here $n,n_0$ grow exponentially in $T$,
so one can take the exponent in \eqref{eq:leak} large enough
for all $j$. Also $e^{d_2}\le1$.
With zero extra offset the second term has expectation
$1-J_c(w)/2$. Increasing the offset by its positive part
costs at most $C_\eta\alpha_j$ by the Lipschitz bound for
$e^{\min(0,x)}$. This proves the required loss whenever
\eqref{eq:combined} holds. In the remaining case,
$A_c(w)\le-10^4\alpha_j$ and for every $U$ at least one of the two signs
gives $d_2\le -10^4\alpha_j$. This also
supplies the required loss.

At a point within $e^{-10D}$ of $c$, all $|z_{\sigma,U}|$
are at most $e^{-10D}$ since $\|U\|+\|b_c\|\le1$ for large
$T$. Choosing list II for $x<0$ and list I otherwise gives
at least
\[
             \one_{\{x\ge-2\}}+\one_{\{x\ge e^{-10D}\}}
\]
as total weight. This choice works simultaneously for all atoms.

\section{A finite Gaussian test population}\label{sec:construction}

We prove Theorem~\ref{th:family}. Write $p(y)=|\suc|Q(y)$ and
$u_q=p^{-1}(q)$, which exceeds two for small $q$. A score passes
at threshold $y\ge u_q$ if its $p$-value is at most $p(y)$. Thus
the score must be at least $y$ for right-sided testing, or have
absolute value at least $y$ for two-sided testing. We use
\[
 t\le \phi(t)/Q(t)\le t+1/t\quad(t>0),\qquad
 Q(t)\asymp e^{-t^2/2}/(1+t)\quad(t\ge0).
\]
Indeed integration by parts gives
$Q(t)=\phi(t)/t-\int_t^\infty \phi(x)x^{-2}\dd x$ for $t>0$.

The common input now has its original law $W\sim\Gamma$.
For each index $j$ we build alternatives near a score threshold
$X_j=s_j S$, where $S$ denotes a scale to be chosen below.
Their purpose is to give a crossing there for
$w\in A_j^\xi$ and to prevent a crossing there for $w\in A_k^{\xi'}$
with $k>j$. Several nearby thresholds will encode all the list
choices needed in Section~\ref{sec:linear}. We first specify
population fractions. We then choose an integer population size
and verify the actual step-up decision.

\subsection{A uniform count of extreme scores}

Use the parameters
\[
 \lambda_0=e^{-12D},\qquad \beta_0=1-\lambda_0,\qquad
 \eta_0=e^{-2D},\qquad L_0=\lceil e^{5D}\rceil,\qquad
 P=\lceil e^{4L_0}\rceil .
\]
The large value of $L_0$ will allow equal weights on the integer
shifts $1,\ldots,L_0$. For $X\ge e^{30D}$ take
$m_X=\lfloor X/\phi(\beta_0 X)\rfloor$ independent standard
normals $G_i$. Assign their indices deterministically to $P$
classes of sizes differing by at most one. Put
\[
 T_i=X(G_i-\beta_0 X),\qquad
 N_X(t)=\#\{i:T_i\ge t\},\qquad
 U_X(z)=\frac1{L_0}\sum_{\ell=1}^{L_0} e^{z-\ell}N_X(z-\ell).
\]

\begin{lem}\label{le:extremecount}
Uniformly in $X$, except with probability $o(D^{-1})$, all of
the following hold.
\begin{enumerate}
\item $\max_i|G_i|\le\beta_0 X+D/X$. All indices with
$T_i\ge-L_0-4$ belong to distinct classes.
\item $U_X(z)\le1+\eta_0$ for every real $z$, and $U_X(z)\ge
1-\eta_0$ for $|z|\le3$.
\item $U_X(z)=0$ for $z>L_0+D$, and $U_X(z)\le2e^{\lambda_0 z}$
for $z\le-12D$.
\end{enumerate}
\end{lem}

\begin{proof}
The expected counting measure of the $T_i$ has density
\[
 c_X e^{-\beta_0 t-t^2/(2X^2)},\qquad
 c_X=m_X\phi(\beta_0 X)/X\in[1-\phi(\beta_0 X)/X,1].
\]
Thus $M_X(t)=\E N_X(t)\le e^{-\beta_0t}/\beta_0$.
The probability of failure of the maximum bound is at most
$2M_X(D)$ by symmetry. Each index has at most $m_X/P$ other
indices in its class. By independence the expected number of
pairs violating the first assertion is at most
$M_X(-L_0-4)^2/P=O(e^{-2L_0})$.

For $t\le-12D$ we claim, outside an event of probability
$o(D^{-1})$, the simultaneous bounds
\begin{align*}
 e^tN_X(t)&\le(1+O(e^{-3D}))e^{\lambda_0 t},\\
 e^tN_X(t)&\ge 1-O(e^{-3D})\qquad(-L_0-4\le t\le-12D).
\end{align*}
To see this, use grid points $t=-12D-i e^{-3D}$ for integers
$i\ge0$. Since $\Var N_X(t)\le M_X(t)$, the chance that
$e^{\beta_0 t}|N_X(t)-M_X(t)|>e^{-3D}$ anywhere on this grid
is at most
\[
 C e^{6D}\sum_{i\ge0}e^{\beta_0(-12D-i e^{-3D})}
       \lesssim e^{9D-12\beta_0D}=o(D^{-1}).
\]
For $|t|\le L_0+5$, in the integral for $M_X(t)$ replacing
$e^{-x^2/(2X^2)}$ by one costs at most
$C(1+t^2)/X^2$ after multiplication by $e^{\beta_0t}$.
This follows by bounding $1-e^{-x^2/(2X^2)}$ by $x^2/(2X^2)$
and integrating from $t$ to infinity. Hence
$e^{\beta_0 t}M_X(t)=1+o(e^{-3D})$ on that interval.
Between grid points use monotonicity of $N_X$ and the factor
$e^{\beta_0 e^{-3D}}$ for its multiplier. This gives the claims
since $\lambda_0(L_0+5)=o(e^{-3D})$.

On $-12D\le t\le D$, it suffices that $e^tN_X(t)\le e^D$.
This holds except with probability $O(D e^{-D})$, by Markov's
inequality at the integers from $\lfloor-12D\rfloor$ to
$\lceil D\rceil$, using $\E e^t N_X(t)\le2$ there and allowing
a factor $e$ between integers. Above $D$ the count vanishes on
the maximum event. In the average defining $U_X(z)$, at most
$13D+2$ arguments lie in $[-12D,D]$. They contribute at most
$(13D+2)e^D/L_0=o(\eta_0)$. All remaining terms are bounded
above by $1+O(e^{-3D})$ before averaging. For $|z|\le3$ those
remaining arguments lie in $[-L_0-4,-12D)$ and give the lower
bound as well. For $z\le-12D$ use the first simultaneous bound
with $e^{\lambda_0(z-\ell)}\le e^{\lambda_0 z}$. This proves
all assertions.
\end{proof}

\subsection{Deterministic choices of the alternatives}

Fix $h>0$. By Proposition~\ref{nv:main}, $p_b(h)$ and $p_9(h)$
are positive. Thus the sets in Proposition~\ref{pr:sets} are
nonempty for large $T$. For every $j$ take a finite
$e^{-10D}$-net $\mathcal C_j$ in the compact
set $\bigcup_{\xi\in\suc}A_j^\xi$, with centers in that set.
For this $j$ enumerate by $a=1,\ldots,M_j$ all pairs $(c_a,f_a)$
of a center in $\mathcal C_j$ and a map
\[
 f_a:\{1,\ldots,P\}\times\{1,\ldots,L_0\}
                         \longrightarrow\{\mathrm I,\mathrm{II}\}.
\]
Each pair gives one level. Use the offsets and scales
\[
 h_a=(a-1)e^{15D},\qquad h_*=\max_{j,\,a\le M_j} h_a,\qquad
 C_*=(h_*+e^{15D})^2,\qquad S=C_*^{10}.
\]
These are finite deterministic numbers, since $P,L_0$ are
fixed before $X$ is chosen. Put
\[
 X_j=s_j S,\qquad I_j=[X_j-C_*/X_j,X_j+C_*/X_j].
\]
We have $X_j>S/2\ge e^{30D}$ for large $D$. The intervals
$I_j$ are disjoint, ordered by $j$ and contained in $[u_q,S]$.
Indeed $u_q=O(\sqrt D)$, and $1-s_j$ and successive gaps
between the $s_j$ are at least $c_h e^{-T}$ for some $c_h>0$.

For each $j$ take a fresh copy of the experiment of
Lemma~\ref{le:extremecount} with $X=X_j$, independent of $W$.
Use the \emph{same} $G_i$ across all levels of this $j$.
At level $a$, for index $i$ of class $r_i$ and shift $\ell$,
use the list $f_a(r_i,\ell)$. Represent its rows by triples
$(U',c',\pi)$ as follows.
\[
\begin{array}{c|l}
 \mathrm I &(0,0,1),\quad
  (\sigma U+b_{c_a},0,\pi_U/2)
       \quad\text{for each atom $U$ of mass $\pi_U$ and each $\sigma=\pm1$},\\
 \mathrm {II}&(0,2,1).
\end{array}
\]
Here $\pi_U$ is the mass in the law at $c_a$. The sign $\sigma$
indexes rows under \emph{both} testing conventions. In list I
the base row is shared by the two signs, and the remaining
weights give the joint atom law of Section~\ref{sec:linear}.

Set $\rho'=\sqrt{1-\|U'\|^2/X^2}$ and
$A'_j=(1+10\alpha_j)/I_0$. For every row take the Gaussian
score and population weight
\begin{align}
 Z'&=\rho' G_i+(1-\beta_0\rho')X+
        \frac{h_a+\ell+c'+U'\cdot(W-c_a)}{X}, \label{eq:row}\\
 \omega'&=\frac{p(X)}{q}\,\frac{A'_j}{L_0}\,
                           e^{-h_a-\ell}\pi . \label{eq:weight}
\end{align}
These are unit-variance scores with strictly positive means.
Indeed $\|U'\|\le1$ for large $D$, and
$(1-\beta_0\rho')X^2\ge\lambda_0 X^2\gg\|c_a\|$ by
\eqref{eq:marker}. At $W=w$,
\begin{equation}\label{eq:countid}
 X(Z'-X)=h_a+\ell+c'+U'\cdot(w-c_a)+\rho' T_i .
\end{equation}
In particular the atom rows in list I give the offsets
$\sigma H_U+A_{c_a}(w)$.

For a given $j,i$ the sum of the weights is at most
$C p(X_j)/q$, since each list has total multiplier at most two
and $\sum_a e^{-h_a}\le2$. Using $1-\beta_0^2\ge\lambda_0$
and $|\idx|=O(D)$, the total alternative weight satisfies
\begin{equation}\label{eq:pi}
 \pi_1\lesssim\sum_j m_{X_j}p(X_j)/q
          \lesssim D e^D e^{-\lambda_0 S^2/8}=o(q).
\end{equation}

\subsection{Counts inside an interval}

Given $W=w$ and the auxiliary normals $G_i$, write
$F_{ja}(y,w)$ for $q/p(y)$ times the total weight of the
passing scores at level $a$ of index $j$. Set
$F_j(y,w)=\sum_a F_{ja}(y,w)$. On the event of
Lemma~\ref{le:extremecount} for $j$ we claim
\begin{equation}\label{eq:near}
 \sup_{y\in I_j}F_j(y,w)
 \begin{cases}
  \ge 1+5\alpha_j &\text{if $w\in A_j^\xi$},\\
  \le 1-5\alpha_j &\text{if $w\in A_k^{\xi'}$ with $k>j$}.
 \end{cases}
\end{equation}

At a fixed level write $X=X_j$, $y=X+(h_a+z)/X\in I_j$.
Integration of the normal hazard yields
\[
 \frac{p(X)}{p(y)}
   =e^{h_a+z}\big(1+O(C_*^2/X^2)\big)
   =e^{h_a+z}(1+o(\eta_0)).
\]
For two-sided tests the opposite tail contributes nothing
here. By the bound on $\max_i|G_i|$ and \eqref{eq:marker},
\[
 Z'\ge(1-2\beta_0)X-(D+2e^{2D})/X>-y
\]
since $\lambda_0 X^2\gg C_*+D+e^{2D}$. For the right tail
\eqref{eq:countid} gives the comparison
\[
 T_i\ge\frac{z-\ell-c'-U'\cdot(w-c_a)}{\rho'} .
\]
Dropping the divisor changes the threshold on $T_i$ by at
most $C(C_*+L_0+e^{2D})/X^2=o(\eta_0)$ since $|z|\le 2C_*$
and $1-\rho'\le X^{-2}$. After dropping it we can lower $z$
by $\eta_0$ for an upper count, or raise $z$ by $\eta_0$ for a
lower count.

For the upper count apply the pointwise bound for either list
to $x=T_i+\ell-z+\eta_0$. The offsets $d_1,d_2$ at $c_a,w$
are independent of $i,\ell$. Thus
\begin{equation}\label{eq:onelevel}
 F_{ja}(y,w)\le (1+o(\eta_0)) A'_j e^{\eta_0}
    \E_{\sigma,U}\sum_{r=1}^2 e^{d_r} U_X(z-\eta_0-d_r).
\end{equation}
In fact a comparison $x\ge-d_r$ contributes the count
$N_X(z-\eta_0-d_r-\ell)$ with multiplier $e^{z-\ell}/L_0$
after taking out $A'_j$ and the tail ratio error.
By Lemma~\ref{le:extremecount} the bound in
\eqref{eq:onelevel} is at most
$(1+4\eta_0)A'_j I_{c_a}(w)$.

For a lower count suppose $w\in A_j^\xi$ and take a center
$c$ within $e^{-10D}$ of $w$. At $z=0$ the input for the lower
comparison is $x=T_i+\ell-\eta_0$. Prescribe list II for
$x<0$ and list I for $x\ge0$ whenever $T_i\ge-L_0-4$.
These indices have distinct classes, so there is a map with all
the prescribed values. Since the same $T_i$ are used at every
level, some level $a$ has both this map and $c_a=c$. This
identifies a crossing among the levels placed in advance. At
$y=X+h_a/X$ the lower list bound gives
\begin{align*}
 F_{ja}(y,w)&\ge (1-o(\eta_0)) A'_j e^{-\eta_0}
 \big[e^2 U_X(\eta_0-2)
     +e^{-e^{-10D}}U_X(\eta_0+e^{-10D})\big]\\
 &\ge 1+5\alpha_j .
\end{align*}
Indeed no index with $T_i<-L_0-4$ contributes to these two
counts. Their arguments lie in $[-3,3]$, and
$\eta_0=o(\min_j\alpha_j)$ by \eqref{eq:margin}.

For the upper bound on the \emph{sum} over levels, note that
$|d_r|\le 3e^{2D}$ by \eqref{eq:marker} and $\|U'\|\le1$.
The right side of \eqref{eq:onelevel} vanishes for
$z>L_0+D+5e^{2D}$. For $z<-12D-5e^{2D}$ it is at most
$C e^{\lambda_0 z}$ by Lemma~\ref{le:extremecount},
$\lambda_0 e^{2D}=o(1)$ and the uniform bound on $I_{c_a}(w)$
in \eqref{eq:list}. At most one offset $h_a$ is at distance
strictly less than $e^{15D}/2$ from $X(y-X)$. All remaining
levels to the left give zero and those to the right give at most
\[
 C\sum_{i\ge0}\exp(-(i+1/2)e^{3D})=o(\eta_0)
\]
in total. This covers exact ties in distance as well. For
$w\in A_k^{\xi'}$ with $k>j$ the possible single nearby level
satisfies
\[
 F_{ja}(y,w)\le
 (1+4\eta_0)(1+10\alpha_j)(1-1000\alpha_j/I_0)
             \le 1-6\alpha_j
\]
by \eqref{eq:list}. This proves \eqref{eq:near}.

\subsection{Counts outside the intervals}

For each $j$, with failure probability $o(D^{-1})$ in its
auxiliary normals, we also have
\begin{equation}\label{eq:far}
 \sup_{\substack{y\ge u_q\\ y\notin I_j}} F_j(y,w)
                         \le e^{-D}\qquad(w\in\cW).
\end{equation}
To see this set $C_1=h_*+L_0+5e^{2D}$. Uniformly over all
rows at this index and $w\in\cW$,
\[
 |Z'|\le |G_i|+\lambda_0 X+C_1/X
\]
by \eqref{eq:row} and $1-\rho'\le X^{-2}$. On the maximum
event this is at most $X+(D+C_1)/X$, so the count vanishes
above $I_j$.

For $u_q\le y\le X$, sum the weights for each $i$ as in
\eqref{eq:pi}. A simultaneous upper bound for $F_j(y,w)$
is
\[
 C\frac{p(X)}{p(y)}\#\{i:|G_i|\ge y-\lambda_0 X-C_1/X\}.
\]
This bound includes both tails. Since $C_1/X=o(1)$ and the
subtraction of $C_1/X$ changes $(y-\lambda_0 X)_+^2$ by at
most $2C_1$, the bound has expectation at most
\[
 C e^{C C_1}\frac{1+y}{1+(y-\lambda_0 X)_+}
 \exp\left(\frac{y^2-X^2+\beta_0^2X^2-(y-\lambda_0 X)_+^2}{2}\right).
\]
Write $r=X(X-y)$. The last exponent equals
$-\lambda_0 r+(\lambda_0 X-y)_+^2/2\le-\lambda_0 r/2$,
since $(\lambda_0 X-y)_+\le\min(\lambda_0 X,X-y)$.
The prefactor ratio is bounded for $y\ge2\lambda_0 X$.
Otherwise $r\ge X^2/2$ and $1+X\le e^{\lambda_0 r/4}$ for
large $D$.

Partition $[C_*,X(X-u_q)]$ into unit intervals in $r$,
shortening the last if necessary. Bound the count on each by
its value at the right endpoint and the multiplier by its value
at the left. The multiplier changes by a factor at most $e^2$
by the normal hazard bound on $[u_q,X]$. Summing the resulting
expectations gives at most
\[
 C\lambda_0^{-1}\exp(C C_1-\lambda_0 C_*/4)=o(e^{-D}/D),
\]
as $\lambda_0 C_* /(C_1+D)\to\infty$. Markov's inequality proves
\eqref{eq:far}. Since $|\idx|=O(D)$, an event $\mathcal G$
depending only on the auxiliary normals gives both
\eqref{eq:near} and \eqref{eq:far} at every index and all
points of $\cW$, with probability $1-o(1)$.

\subsection{Finitely many copies and the null scores}

Take a finite $e^{-10D}$-net in the compact support of $B$,
with representatives in that support. Assign each loading to
a nearest representative, breaking ties by a fixed ordering, and
use the resulting deterministic probabilities. Let $N_*$ be
the number of representatives plus the total number of weighted
alternative rows before replication. Both counts are finite and
independent of the population size. Take \emph{any} integer
\[
                          m\ge N_* e^{10S^2}.
\]
Use $\lfloor m\omega'\rfloor$ identical copies of each
alternative row. All remaining slots are nulls, at least a
fraction $1-q$ by \eqref{eq:pi}. Distribute them among
representatives in the specified proportions with error below
one copy per representative, by rounding down and then rounding
up as many nonintegral entries as needed. For each null with
representative $V$ use the score
\begin{equation}\label{eq:null}
              V\cdot W/S+\sqrt{1-\|V\|^2/S^2}\,E ,
\end{equation}
with a private standard normal $E$ independent of all the other
inputs and of all other private normals. These are unit-variance
centered scores by \eqref{eq:dimensions}. Together with the
alternatives this gives a finite jointly Gaussian vector.
All choices of coefficients and multiplicities are deterministic.

Let $N_0(y)$ and $N_1(y)$ count passing nulls and alternatives,
respectively, and put $\mathcal N_q(y)=mp(y)/q$. Rounding the alternatives
costs at most
\begin{equation}\label{eq:round}
 \left|N_1(y)/\mathcal N_q(y)-\sum_j F_j(y,W)\right|
 \le\frac{q N_*}{mp(S)}=o(q)\qquad(u_q\le y\le S).
\end{equation}
Given $W=w\in\cW$ and all auxiliary normals, with conditional
probability $1-o(1)$ uniformly in these inputs, we have
\begin{equation}\label{eq:true}
 \frac{N_0(y)}{mp(y)}=(1+o(1))\mix_{y/S}(w)
                          \qquad(u_q\le y\le S)
\end{equation}
simultaneously.

For the proof, the tail with orientation $\xi\in\suc$ of a
score in \eqref{eq:null} has conditional probability
$Q(y+\Delta')$, with
\[
 y+\Delta'=\frac{y-\xi V\cdot w/S}{\sqrt{1-\|V\|^2/S^2}},
 \qquad
 \Delta'=-\xi V\cdot w/S+y\|V\|^2/(2S^2)+O(e^{4D}/S^3).
\]
Here $|\Delta'|=O(e^{3D}/S)$ by \eqref{eq:dimensions} and
\eqref{eq:marker}. Integrating the hazard gives
\begin{align*}
 \log\frac{Q(y+\Delta')}{Q(y)}
 &=-y\Delta'+O(|\Delta'|+(\Delta')^2)\\
 &=\xi(y/S)V\cdot w-(y/S)^2\|V\|^2/2+o(1).
\end{align*}
Replacing any loading by its representative changes the
displayed exponent by $O(e^{-8D})$. Sum over orientations
and divide by $p(y)=|\suc|Q(y)$. Averaging over the exact
representative probabilities now gives
$(1+o(1))\mix_{y/S}(w)$, for one tail as well as two.
The null fraction tends to one, and rounding the proportions
costs at most $N_*/m$ in the conditional mean of $N_0(y)/m$.

It remains to control the realized counts. The conditional
mean of $N_0(y)/m$ is Lipschitz with an absolute constant,
since the conditional standard deviations in \eqref{eq:null}
are at least $1/2$. The conditional variance of $N_0(y)/m$
is at most $1/m$
by independence of the private normals. Use a deterministic
grid on $[u_q,S]$ of mesh at most $e^{-2S^2}$ with at most
$2+S e^{2S^2}$ points including the endpoints. By Chebyshev's
inequality the probability of an error above $e^{-2S^2}$
anywhere on this grid is at most
$(2+S e^{2S^2})e^{4S^2}/m=o(1)$. Monotonicity and the Lipschitz
bound give error $O(e^{-2S^2})$ throughout the interval.
These absolute errors and the rounding error are negligible
relative to $p(y)\mix_{y/S}(w)$, since
\[
 p(y)\mix_{y/S}(w)\ge p(S)\exp(-2e^{3D})\ge e^{-S^2}
\]
for large $D$. This proves \eqref{eq:true}.

\subsection{The rank selected by the step-up rule}

When a crossing exists the largest successful rank $R$ satisfies
\[
 Y=p^{-1}(qR/m)=
 \min\{y\ge u_q:N_0(y)+N_1(y)\ge \mathcal N_q(y)\}.
\]
Indeed a crossing with $r$ passes has $r\ge1$ and
$p(y)\le qr/m$. Thus $r$ is successful and $p^{-1}(qR/m)\le y$.
Conversely the threshold $p^{-1}(qR/m)$ gives a crossing and
has exactly $R$ passes, since any larger count there would
give a larger successful rank. This argument allows tied scores.

Suppose $w\in A_k^\xi$, $\mathcal G$ holds, and the uniform
estimate \eqref{eq:true} holds. There is a crossing in $I_k$
by \eqref{eq:near}, \eqref{eq:round} and \eqref{eq:margin}.
There is none in $[u_q,S]$ outside all intervals. In fact there
the total count divided by $\mathcal N_q(y)$ is at most
\[
 O(Dq)+(1+o(1))q e^{F(T)+\gamma T}=o(1)
\]
by \eqref{eq:far}, \eqref{eq:caps} and $F(T)=(d-2)T$.
For $y\in I_j$ we have
\[
 |y/S-s_j|\le2C_*/S^2,\qquad
 \sup_{0\le s\le1}|\partial_s\log\mix_s(w)|\le2e^{3D}.
\]
The second inequality follows by differentiating the bounded
shift mixture and using \eqref{eq:dimensions} and
\eqref{eq:marker}. Hence $\mix_{y/S}(w)=(1+o(1))\mix_{s_j}(w)$
there. If $j<k$, then throughout $I_j$ the total count divided
by $\mathcal N_q(y)$ is at most
\[
 1-5\alpha_j+O(Dq)+(1+o(1))q e^{F(t_j)+\gamma T}<1
\]
by \eqref{eq:near}, \eqref{eq:far}, \eqref{eq:caps} and
\eqref{eq:margin}. This excludes every earlier crossing.
Consequently $Y\in I_k$, and
\[
                  \FDP=\frac{q N_0(Y)}{mp(Y)}
                              =(1+o(1))q\mix_{s_k}(w).
\]

Independence of $\mathcal G$ from $W$ and the uniform
conditional probability in \eqref{eq:true} allow us to
integrate this estimate on the disjoint sets of
Proposition~\ref{pr:sets}. Using
$\mix_{s_k}\ge\Lambda_{s_k}^\xi/|\suc|$ gives
\[
 \FDR\ge(1-o(1))\frac{q}{|\suc|}
             \sum_{k\in\idx}\sum_{\xi\in\suc}P_k^\xi(A_k^\xi).
\]
The sign average cancels the multiplicity of orientations.
Since $|\idx_1|=(\rho-3\eta)T/h+O(1)$ and
$|\idx_2|=(1-\rho-\eta)T/h+O(1)$, \eqref{eq:setprob} yields
\begin{equation}\label{eq:limit}
 \liminf_{q\downarrow0}\frac{\FDR}{qD}\ge
 \frac{1}{d+\tau}\left((\rho-3\eta)\frac{p_b(h)}h+
                  (1-\rho-\eta)\frac{p_9(h)}h\right).
\end{equation}

\subsection{Positive definiteness and the limiting coefficient}

The covariance of the nulls alone dominates $(1-C e^D/S^2)I$
by their private components. By \eqref{eq:dimensions},
\eqref{eq:row} and \eqref{eq:null}, all off-diagonal covariances
involving a null have absolute value $O(e^D/S^2)=o(q)$.

At fixed $q$ and $m$ replace every alternative copy $Z'$,
of mean $\mu'$, by
\[
           \mu'+\sqrt{1-\theta^2}\,(Z'-\mu')+\theta E',
                       \qquad 0<\theta<1,
\]
with a separate independent standard normal $E'$ for each copy,
independent of all original inputs. The means and variances
are unchanged and every coordinate now has a private component
of positive variance. This gives positive definite covariance
and preserves the bounds involving nulls. As $\theta\downarrow0$
the scores converge almost surely under this coupling. For
the fixed finite vector, no marginal $p$-value equals a rank
cutoff with positive probability. Hence almost surely all
comparisons with the finitely many cutoffs are eventually
unchanged. Bounded convergence permits a deterministic choice
of $\theta$ changing the FDR by at most $q^2$, which leaves
\eqref{eq:limit} intact.

Hence the left side of \eqref{eq:limit} may be replaced by
$\liminf_{q\downarrow0} \mathfrak F(q)/(qD)$, with the supremum from
Section~\ref{sec:main}. For $b=8.573$ and $\rho=17/21$, send
$\eta$ and $\tau$ to zero on the right side for each fixed $h$.
All choices of $\eps,\gamma,\kappa,J,\beta$ have already
served their purpose in proving the bound for each fixed
parameter tuple. Then send $h\downarrow0$, using
Proposition~\ref{nv:main} for the two limits of $p_{b'}(h)/h$.
The resulting coefficient is
\[
 \frac{\rho\calH_b+(1-\rho)\calH_9}{d}
       =\frac{17\calH_b+4\calH_9}{17(3+b/4)} .
\]
For every strictly smaller target, fix the parameters giving
a strict margin before taking $q$ small. The construction
works for every sufficiently small $q$ and every sufficiently
large finite $m$ depending on $q$ and those fixed parameters.
This proves Theorem~\ref{th:family}.

\section{The two Gaussian grid probabilities}\label{nv:sec}

In this section $b$ can again be any positive real number until
the numerical evaluation. With notation local to this section,
use the normalization $I=b/8$ and $V(t)=8\log\cosh(t/2)$,
so $\mathcal V_b(t)=I V(t)$.
Recall
\[
 p_b(h)=\Pr\!\left\{\mathcal X_b(jh)<\mathcal V_b(jh)/2
                  \text{ for all }j\in\mathbb Z\setminus\{0\}\right\},
 \qquad
 \mathcal H_b=\lim_{h\downarrow0}\frac{p_b(h)}h .
\]

\begin{prop}\label{nv:main}
For $b>0$ the process $\mathcal X_b$ exists, $p_b(h)>0$
for $h>0$, and $\mathcal H_b$ exists and is positive.
For the choices in \eqref{eq:ratio},
\begin{equation}\label{nv:result}
 \mathcal H_{8.573}>0.41023147667,\qquad
 \mathcal H_9>0.42065903405,\qquad
 \mathcal R_*>0.0990055 .
\end{equation}
\end{prop}

First we relate the limit to the return probability of
a smooth path started with a negative derivative. We bound that
probability by counting upward crossings. At a first return the
path must have been negative at every interior time. We use this
condition by predicting a finite list of interior values from
the endpoint derivatives and three more Gaussian variables.
The proof of the numerical inequalities includes a finite
calculation in \texttt{verify\_lower.py}, specified below.

\subsection{From a grid to a return}

Write $\phi$ for the standard normal density and $Q$ for its
upper tail. With independent standard normals $N_j$ put
\[
 a_t=\tanh(t/2),\qquad
 X(t)=2\sum_{j=1}^\infty\frac{a_t^j}{\sqrt j}\,N_j,\qquad
 Y(t)=X(t)-\sqrt I\,V(t)/2,\qquad Z(t)=\sqrt I\,Y(t).
\]
On each compact interval the series and each of its derivatives
converge absolutely and uniformly almost surely. Indeed the
expected suprema of the absolute summands for each derivative
order are summable by geometric decay. The covariance of $X$ is
\begin{equation}\label{nv:series}
 K_{\rm G}(s,t)=-4\log(1-a_s a_t)
        =\tfrac12\{V(s)+V(t)-V(t-s)\}.
\end{equation}
Thus we may take $\mathcal X_b=\sqrt I\, X$.
Also $X'(0)=N_1$, and values of $X$ at any distinct positive
times have nonsingular covariance, by the Vandermonde matrix
of the first powers of the distinct positive $a_t$.

Almost surely $X(t)=o(|t|)$ as $|t|\to\infty$.
The Gaussian tail bound using $V(t)=O(|t|)$ gives this on
the integers by summation. To fill the gaps, the integral of
$|X'|$ over each unit interval has second moment at most one
since the derivative variance is one by \eqref{nv:series}.
Apply Markov's inequality to the square and sum again.
Consequently $Y(t)\to-\infty$ at both ends. There is almost
surely no $t>0$ with $Y(t)=Y'(t)=0$. On a compact interval
away from zero, the densities of $Y(t)$ are uniformly bounded.
On $\sup |Y''|\le M$ such a tangency would give
$|Y|\le M\delta^2$ at some point of a mesh with $O(1/\delta)$
points and gaps at most $\delta$. The union bound tends to
zero. Exhaust the positive half-line by compact intervals and
let $M$ increase.

Under weighting by $e^{Z(s)}$ the process of differences
$Z(s+t)-Z(s)$ has the original law of $Z(t)$. Indeed this
weight has mean one, leaves the covariance unchanged and adds
$I\{K_{\rm G}(s+t,s)-V(s)\}$ to the mean of each difference by
completing the square. At fixed $h>0$ put
\[
                 M_n=\mathbb E\max_{0\le j\le n} e^{Z(jh)} .
\]
There are almost surely no ties on this grid. Split according
to the maximizing index $j$ and use the change of measure at
$jh$. Each summand is the probability of strict negativity
at the nonzero grid points from $-jh$ to $(n-j)h$. It is at
least $p_b(h)$ and, off the first and last $k$ indices, at
most its analogue with indices from $-k$ to $k$. Letting $n$
and then $k$ increase shows $M_n/(n+1)\to p_b(h)$.
Removing the first point and changing measure at $h$ gives
\[
 M_n-M_{n-1}=
 \mathbb E\big(1-\exp\{\max_{1\le j\le n}Z(jh)\}\big)_+.
\]
These differences decrease and their averages converge to
$p_b(h)$. Hence
\begin{equation}\label{nv:grid}
 p_b(h)=
 \mathbb E\big(1-\exp\{\sup_{j\ge1}Z(jh)\}\big)_+ .
\end{equation}

Put $A=-X'(0)$. We claim
\begin{equation}\label{nv:return}
 \mathcal H_b=\sqrt{I/(2\pi)}(1-L_b),\qquad
 L_b=\frac1{\phi(0)}\mathbb E
       \left[A_+\mathbf 1_{\{\exists t>0:\ Y(t)\ge0\}}\right].
\end{equation}
For paths with a positive value at some positive time the
integrand in \eqref{nv:grid} vanishes for all sufficiently
small $h$. Otherwise, almost surely $A>0$ and $Y(t)<0$
for every $t>0$, using the absence of tangencies. The
supremum then occurs at $h$ for all sufficiently small $h$
by strict decrease near zero and the limit at infinity.
After division by $h$ the integrand tends to $\sqrt I\,A$
on these paths and is dominated for $h\le1$ by
$\sup_{[0,1]}|Z'|$, integrable by the series. Dominated
convergence and $\mathbb E A_+=\phi(0)$ give \eqref{nv:return}.
The strictly negative paths with $A>0$ have positive
probability. Indeed with $X_*(t)=X(t)-2a_tN_1$, the supremum
of $(X_*(t)-\sqrt I V(t)/2)/(2a_t)$ over $t>0$ is finite
almost surely, by the limit at infinity and $X_*(t)=O(t^2)$
at zero. The independent $N_1$ can be strictly below the
negative of this supremum and below zero. This proves positivity
in both \eqref{nv:grid} and \eqref{nv:return}.

\subsection{A first crossing and its endpoint derivatives}

Take a finite symmetric set $\mathcal A\subset(-1,1)$.
For $t>0$ set
\begin{equation}\label{nv:params}
 \begin{aligned}
 u&=2\log\cosh(t/2),&
 r&=1-e^{-u}=\tanh^2(t/2),&
 p&=\tanh(u/4)=\tanh^2(t/4),\\
 \lambda&=(2/r-2/u-1)^{1/2},&
 z&=\sqrt{2I},&
 t_y&=t/2+2\operatorname{arctanh}(\sqrt p\,y).
 \end{aligned}
\end{equation}
Here $0<t_y<t$ for $|y|<1$. The quantity
$\lambda^2=\coth(u/2)-2/u$ increases from zero to one
since $\sinh v>v$ for $v>0$.
If $f_t$ is the density of $Y(t)$, then
\begin{equation}\label{nv:cross}
 L_b\le\frac1{\phi(0)}\int_0^\infty f_t(0)\,
 \mathbb E\left[A_+Y'(t)_+
   \mathbf 1_{\{Y(t_y)\le0\ \forall y\in\mathcal A\}}
                                     \mid Y(t)=0\right]\,\mathrm dt.
\end{equation}
In fact, on $A>0$ a first return in $(1/m,m)$ has positive
derivative and strict negativity at the indicated interior
times. By continuity the interior conditions still hold near
that return. For sufficiently small $\epsilon>0$ the integral
on $[1/m,m]$ of
\[
 \epsilon^{-1}Y'(t)_+
       \mathbf 1_{\{-\epsilon\le Y(t)\le0\}}
       \mathbf 1_{\{Y(t_y)\le0\ \forall y\in\mathcal A\}}
\]
is at least one, by the last increase to zero. Multiply by
$A_+$ and apply Fatou's lemma. On this compact interval
conditioning on $Y(t)$ gives the desired limit of the expected
integral. Each interior value has positive conditional variance
by \eqref{nv:series}, so at fixed $t$ the conditional expectation
is continuous in the conditioning value, using Gaussian
regression. The conditional derivative second moments and
the one-time densities are uniformly bounded for conditioning
values near zero. Finally increase $m$ to infinity.

The mean and variance of $Y(t)$ are $-2\sqrt I\,u$ and $4u$.
The variables $(A,Y'(t))$ have variances one, covariance $r-1$,
means $(0,-2\sqrt{Ir})$ and covariances
$(-2\sqrt r,2\sqrt r)$ with $Y(t)$ by \eqref{nv:series}.
Conditionally on $Y(t)=0$, their means are both $-\sqrt{Ir}$,
their variances $1-r/u$ and their covariance $r-1+r/u$.
Thus, with independent standard normals $G,H$,
\begin{equation}\label{nv:ends}
 (A,Y'(t))=\sqrt{r/2}\,(G-z+\lambda H,\ G-z-\lambda H).
\end{equation}
The product of positive parts vanishes unless
$x=G-z>\lambda|H|$. Since $\mathrm du/\mathrm dt=\sqrt r$
and $f_t(0)/\phi(0)=e^{-Iu/2}/(2\sqrt u)$, the integral
in \eqref{nv:cross} without the interior tests is
\begin{equation}\label{nv:U}
 \begin{aligned}
 U_b&=\int_0^\infty w(u)J(\lambda)\,\mathrm du,&
 w(u)&=\tfrac14 e^{-Iu/2}\sqrt{r/u},\\
 J(v)&=\int_0^\infty\phi(z+x)
                \mathbb E[(x^2-v^2 H^2)_+]\,\mathrm dx .
 \end{aligned}
\end{equation}

\subsection{Predicting interior values of the Gaussian bridge}
The path $Y$ conditioned on $Y(t)=0$ is a Gaussian bridge,
since $Y(0)=0$ identically. Any positive interior value
rules out $t$ as a first return. We will subtract a lower
bound for this overcount from $U_b$.

For $|y|<1$ set
\[
 R_y=\frac{p(1-y^2)}{1-p^2y^2},\qquad
 c_y=2\operatorname{arctanh}(py),\qquad
 L_y=\frac1{\lambda^2}\left(
       \frac{2c_y}{u}-\frac{y(1-p^2)}{1-p^2y^2}\right).
\]
Conditionally on $Y(t)=0$ we have
\begin{equation}\label{nv:bridge}
 \frac{Y(t_y)}{\sqrt2}=
        z\log(1+R_y)-R_y G+\lambda L_y H+W_y ,
\end{equation}
where the residuals $W_y$ are jointly centered Gaussian and
independent of $G,H$. To check this, the identities
\[
 \tanh(t_y/2)=\frac{\sqrt p(1+y)}{1+py},\qquad
 K_{\rm G}(t_y,t)=2u+4c_y,\qquad
 K_{\rm G}(t_y,t)-V(t_y)=4\log(1+R_y)
\]
follow from \eqref{nv:series} and \eqref{nv:params}.
Hence $Y(t_y)$ has conditional mean
$\sqrt I\{K_{\rm G}(t_y,t)-V(t_y)\}/2$. Its unconditioned covariances
with $A,Y'(t)$ are $-2\tanh(t_y/2)$ and
$2(\sqrt r-\tanh((t-t_y)/2))$. Subtract their projections
on $Y(t)$ by adding $K_{\rm G}(t_y,t)\sqrt r/(2u)$ to the first and
subtracting it from the second. Taking the sum and difference
as in \eqref{nv:ends} gives the two coefficients of
\eqref{nv:bridge} after division of the response by $\sqrt2$.

Put $E_y=(W_y+W_{-y})/2$ and $O_y=(W_y-W_{-y})/2$.
These families are independent and have covariance kernels
\begin{align}
 B(y,v)&=\log\frac{(1-p^2y^2)(1-p^2v^2)}
                       {(1-p^2)(1-p^2 y^2v^2)}
      -\frac{p^2(1-y^2)(1-v^2)}
                  {(1-p^2y^2)(1-p^2v^2)},\label{nv:even}\\
 C(y,v)&=2\operatorname{arctanh}(pyv)-2c_y c_v/u-\lambda^2 L_yL_v ,
                                                      \label{nv:odd}
\end{align}
respectively. Indeed the increments of $X/\sqrt2$ from $t/2$
at the times $t_y$ for $-1\le y\le1$ have the law of
\[
                \sqrt2\sum_{m\ge1}\frac{p^{m/2}y^m}{\sqrt m}\,N_m
\]
by stationarity of increments and \eqref{nv:series}.
To obtain the residuals take differences from $y=-1$
and remove projections on the full endpoint difference
and both endpoint derivatives. The derivatives can be
taken in $y$ by a common nonzero rescaling. Their difference
uses even powers and their sum uses odd powers, corresponding
to the centered $G$ and $H$ directions in \eqref{nv:ends}
after the projection on the endpoint difference.
The even part before removing $G$ has coefficients
$p^j(y^{2j}-1)/\sqrt j$, $j\ge1$. Summing the series and
subtracting $R_yR_v$ gives \eqref{nv:even}. The odd part before
the endpoint projection has covariance
$2\operatorname{arctanh}(pyv)$ and covariance $2c_y$ with
$X(t)/\sqrt2$, whose variance is $2u$. Subtracting that
projection and then the $H$ projection gives \eqref{nv:odd}.

\subsection{Three further Gaussian variables}

Fix $a=13/20$, $d=41/50$, $f=89/100$, and put
\[
 D(y,v)=B(y,v)-\frac{B(y,0)B(v,0)}{B(0,0)},\qquad
 F(y,v)=C(y,v)-\frac{C(y,a)C(v,a)}{C(a,a)} .
\]
Besides $G,H$, condition on three independent standard normals.
In the rest of this section $h$ names one of these variables.
They are
\[
 \begin{aligned}
 h&=\operatorname{sign}(H)\,\frac{O_a}{\sqrt{C(a,a)}},\\
 k&=\frac{E_d-E_0 B(d,0)/B(0,0)}{\sqrt{D(d,d)}},\\
 \ell&=\operatorname{sign}(H)\,
           \frac{O_f-O_a C(f,a)/C(a,a)}{\sqrt{F(f,f)}} .
 \end{aligned}
\]
Take the sign at zero to be one. The common sign in the odd
terms preserves their joint law given $G,H$.

All denominators above are positive. In the series about the
midpoint, the even derivative projection removes the sequence
proportional to $m$ inside the coefficients of
$\sqrt{2p^m/m}\,N_m$ for even $m$. Thus $E_0$ has positive
variance since its sequence before projection is the constant
$-1$. After also removing $E_0$ the sequence $d^m-1$ is
nonzero modulo affine sequences on the even indices.
On the odd indices $a^m,f^m$ are linearly independent modulo
affine sequences, by taking limits as $m\to\infty$ and
then using $a<f$. This proves the other assertions since
the endpoint difference and odd derivative use the constant
and linear sequences on those indices.

In the region $x>\lambda|H|$ put $\omega=\lambda|H|/x$.
Define
\begin{align}
 e_y^2={}&F(y,y)-F(y,f)^2/F(f,f) \notag\\
         &+D(y,y)-D(y,d)^2/D(d,d)+B(y,0)^2/B(0,0).\label{nv:e}
\end{align}
For $y=\theta\operatorname{sign}(H)$ the conditional probability
of $Y(t_y)>0$ is $Q(P_\theta)$, where
\begin{align}
 e_\theta P_\theta={}&z(R_\theta-\log(1+R_\theta))
                         +xR_\theta-x\omega L_\theta\notag\\
       &-\frac{h C(\theta,a)}{\sqrt{C(a,a)}}
        -\frac{k D(\theta,d)}{\sqrt{D(d,d)}}
        -\frac{\ell F(\theta,f)}{\sqrt{F(f,f)}} .\label{nv:threshold}
\end{align}
Indeed, regression in \eqref{nv:bridge} removes the two odd
directions and one even direction. The even direction of
$E_0$ is retained, which gives the last term in \eqref{nv:e}.
Positivity of $e_y$ is proved below.

Because $\mathcal A$ is symmetric, the conditional probability of
at least one positive interior value used in \eqref{nv:cross}
is at least the largest of these individual probabilities.
Consequently
\begin{equation}\label{nv:gain}
 \begin{split}
 L_b&\le U_b-C_b,\\
 C_b&=\int_{u,x>0,\ 0<\omega<1}
       \frac{2w(u)}{\lambda}\,x^3(1-\omega^2)\phi(z+x)
         \phi(x\omega/\lambda)
          \max_{\theta\in\mathcal A} Q(P_\theta)
                 \dd u\dd x\dd\omega\dd\gamma_3 .
 \end{split}
\end{equation}
Here $\gamma_3$ is the standard Gaussian law of $(h,k,\ell)$.
The factor two comes from the two signs of $H$, and the
factor $x/\lambda$ in changing variables from $|H|$ to
$\omega$ accounts for the third power of $x$.

\subsection{Enclosures on intervals of \texorpdfstring{$u$}{u}}

For any fixed finite list of arguments the kernels $B,C,D,F$
are nondecreasing in the positive semidefinite order as $p$
increases. Indeed the variance of a linear combination
$\sum_j\alpha_j W_{y_j}$ is
\[
 \min_{l,b',c'}\sum_{m\ge1}\frac{2p^m}{m}
 \left(\sum_j\alpha_j(y_j^m-(-1)^m)
     -l(1-(-1)^m)-b'm-c'm(-1)^{m-1}\right)^2 .
\]
The three projection coefficients range over the real line.
Each objective is nondecreasing in $p$. This covers the even
and odd parts. Enlarging the projection space by $E_0$ or
$O_a$ is equivalent to adding its unprojected version, as the
original projections are already available. Their sequences
in parentheses do not depend on $p$. This proves the same
monotonicity for $D,F$ and for the two residual variances in
\eqref{nv:e} after projecting further at $f$ or $d$.

For $q_0=p^2$ and $s=q_0(1-y^2)/(1-q_0 y^2)$, direct
differentiation of \eqref{nv:even} gives
\[
 B(y,0)=-\log(1-s)-s
       =\int_0^{q_0}\frac{t}{1-t}
                \frac{(1-y^2)^2}{(1-ty^2)^2}\dd t>0 .
\]
In particular $B(y,0)/B(0,0)$ is a weighted average of a
nondecreasing function on an expanding initial interval,
so is nondecreasing. The final term of \eqref{nv:e} is
therefore positive and nondecreasing. This proves these
properties for $e_y$.

For $0\le y<1$, the quantities
\[
 R_y,\qquad R_y-\log(1+R_y),\qquad
 D_0=\frac{(1+p^2)\atanh p-p}{p^3},\qquad D_0L_y
\]
are nonnegative and nondecreasing in $p$. This is immediate
for the first two. For the others use
\[
 D_0=\int_0^1\frac{1+t^2}{1-p^2t^2}\dd t,\qquad
 D_0L_y=2yR_y\int_0^1
       \frac{1-t^2}{(1-p^2t^2)(1-p^2 y^2t^2)}\dd t .
\]
The identities follow by partial fractions and
$\int_0^1(1-p^2t^2)^{-1}\dd t=\atanh(p)/p$,
using $\lambda^2=((1+p^2)\atanh p-p)/(2p\atanh p)$.

On each small interval of $u$ write $-,+$ for the left
and right endpoint values, $\Delta$ for right minus left.
Obtain enclosures for the first three coefficients of
$P_\theta$ in \eqref{nv:threshold} at $\theta=y\ge0$ by
bounding each factor at the endpoints and writing
$L_y=(D_0L_y)/D_0$. For $(M,v)=(C,a),(D,d),(F,f)$
the positive semidefinite order gives
\begin{equation}\label{nv:cov}
 |M(y,v)-M_\pm(y,v)|
       \le \sqrt{\Delta M(y,y)\Delta M(v,v)}
\end{equation}
by the two-by-two determinant inequality on the increments.
Intersect the two intervals and divide by a positive
$e_y\sqrt{M(v,v)}$ between its endpoint values, accounting
for either sign of the numerator. At $y=0$, $L_y$ and all
three covariances in these ratios vanish. For negative
$\theta$ reverse the signs of $L_y$ and the two odd
covariances at $y=|\theta|$.

\subsection{Lower sums for the overcount}

Divide the $u$ interval of each box in
$(u,x,\omega,h,k,\ell)$ into small intervals. Put
$X_*=(1,x,x\omega,h,k,\ell)^\top$ and choose one
$\theta\in\mathcal A$ on the whole box. On each small
interval write $c_i$ and $\delta_i$ for the midpoint and radius
of the enclosure of the coefficient of $(X_*)_i$ in
$P_\theta$ given above. They depend only on the small interval
within this box. With $\rho_i$ the maximum of $\delta_i$
over these intervals, put
\[
  P^*=c^\top X_*,\qquad
  \eta=\sum_i\rho_i\sup_{\rm box}|(X_*)_i| .
\]
Then $P_\theta\le P^*+\eta$. On the box use the measure
\[
 \frac{2w(u_+)}{\lambda_+\sqrt{2\pi}}\,
       x^3\phi(z+x)(1-\omega^2)
           \dd u\dd x\dd\omega\dd\gamma_3 ,
\]
where $u_+$ is the right endpoint of the small interval
containing $u$. Denote its mass by $m_*$ and expectation
after normalization by $\mathbb E_*$. The first factor
bounds the corresponding one in \eqref{nv:gain} from below
since $\lambda$ increases and $w$ decreases. Indeed
$r/u=\int_0^1 e^{-us}\dd s$.

\begin{lem}\label{nv:boxlemma}
Put $\mu=\mathbb E_*P^*$ and $\sigma=\mathbb E_*[(P^*)^2]$.
The contribution of this box to $C_b$ is at least
\begin{equation}\label{nv:box}
 m_* Q(\mu+\eta)
   \exp\left[-\tfrac12\left(
     \mathbb E_*(x^2\omega^2)\,\mathbb E_*(\lambda_-^{-2})
                      +\sigma-\mu^2\right)\right].
\end{equation}
\end{lem}
\begin{proof}
Use the chosen $\theta$ in \eqref{nv:gain}. Bound
$\phi(x\omega/\lambda)$ from below by using $\lambda_-$, then
substitute $Q(P^*+\eta)=\int_0^\infty\phi(P^*+\eta+t)\dd t$.
Apply Jensen's inequality to the exponential of the sum of
the two exponents at each $t$. The first has mean
$-\mathbb E_*(x^2\omega^2)\mathbb E_*(\lambda_-^{-2})/2$
by independence. For the second use
$\mathbb E_*[(P^*+\eta+t)^2]=(\mu+\eta+t)^2+\sigma-\mu^2$.
Integration over $t$ proves the bound.
\end{proof}

Only moments of order at most two are needed. For each
$u$ interval and each choice of $\theta$ compute
\[
 \alpha_i=\mathbb E_*c_i,\qquad
 \beta_{ij}=(2-\mathbf 1_{\{i=j\}})\mathbb E_*[c_i c_j]
                    \quad(j\le i).
\]
Thus
\[
  \mu=\sum_i\alpha_i\mathbb E_*(X_*)_i,\qquad
  \sigma=\sum_{i\ge j}\beta_{ij}
                  \mathbb E_*[(X_*)_i(X_*)_j].
\]
For an $x$ interval $[a_1,a_2]$ the integrals
$I_m=\int_{a_1}^{a_2} x^m\phi(z+x)\dd x$ follow by
integration by parts,
\begin{align*}
 I_0&=Q(z+a_1)-Q(z+a_2),\\
 I_1&=\phi(z+a_1)-\phi(z+a_2)-zI_0,\\
 I_{m+1}&=a_1^m\phi(z+a_1)-a_2^m\phi(z+a_2)
                       +m I_{m-1}-z I_m\qquad (1\le m\le4).
\end{align*}
The mass in $x$ is $I_3$ and the moments are
$I_4/I_3,I_5/I_3$. For $\omega$ integrate the polynomials
$\omega^j(1-\omega^2)$ for $0\le j\le2$. For each of $h,k,\ell$
use the same normal recurrence with $z=0$ and mass $I_0$.

\subsection{An upper sum for the unrestricted crossings}

For $U_b$ in \eqref{nv:U}, assume $b=8.573$ or $b=9$, so
$z=\sqrt{b/4}>1$. Define
\[
  T(v)=\int_0^\infty y^2\phi(y)Q(z+vy)\dd y .
\]
We have $J(0)=(1+z^2)Q(z)-z\phi(z)$ and $T(0)=Q(z)/2$.
Differentiating under the integrals for $v\ge0$ gives
$J'(v)=-4vT(v)$ and
\begin{align*}
 G_0(v)=-T'(v)
 &=\int_0^\infty y^3\phi(y)\phi(z+vy)\dd y\\
 &=\frac{\phi(z)\phi(0)}{(1+v^2)^2}
      \big(2+c^2-(3+c^2)c\, Q(c)/\phi(c)\big),
                  \qquad c=\frac{zv}{\sqrt{1+v^2}} .
\end{align*}
For the last equality substitute $a=y\sqrt{1+v^2}$. The
integrals $m_j=\int_0^\infty a^j e^{-a^2/2-ca}\dd a$ satisfy
$m_0=Q(c)/\phi(c)$, $m_1=1-c m_0$ and
$m_{j+1}=j m_{j-1}-c m_j$ for $j\ge1$, giving the formula
from $m_3$. The integrand defining $G_0$ is decreasing
and convex in $v$ since $\phi$ is decreasing and convex
on $[1,\infty)$.

With step $\Delta=1/8000$ through $v=1$, start at the exact
values of $T(0),J(0)$ and use
\begin{align*}
 T^-_{v+\Delta}
      &=T^-_v-\Delta(G_0(v)+G_0(v+\Delta))/2,\\
 J^+_{v+\Delta}
      &=J^+_v-4T^-_v(v\Delta+\Delta^2/2)
                      +4G_0(v)(v\Delta^2/2+\Delta^3/3).
\end{align*}
The trapezoid bounds the subtracted integral in the first
line from above. The inequality $T(v+x)\ge T^-_v-xG_0(v)$
for $x\ge0$ gives the second line. Thus $T^-\le T$ and
$J^+\ge J$ at the nodes. Interpolate $J^+$ linearly in
$v^2$ at intermediate arguments, valid since $J$ is
convex and decreasing as a function of $v^2$.

Use the trapezoidal rule on $[0,36]$ with step $1/960$
in $u$ for $w(u)J(\lambda)$, adding
$J(0)e^{-18I}/(2I)$ for the tail by $r/u\le1$.
This is an upper bound since $w$ and $J(\lambda)$ are
nonnegative, decreasing and convex in $u$. Indeed $w$ is
log convex by the integral formula for $r/u$ and H\"older's
inequality. Also $\lambda^2=\coth(u/2)-2/u$ is concave.
This follows by differentiating twice and using
$\sinh^3 v\ge v^3\cosh v$ for $v\ge0$. To prove the latter,
compare coefficients in $\sinh(3v)-3\sinh v$ and
$4v^3\cosh v$. For $k\ge1$ we have
$3^{2k+1}-3\ge4(2k+1)(2k)(2k-1)$, with equality
for $k=1,2$ and the inequality thereafter by induction.
Composition with the convex decreasing function of $v^2$
gives the stated convexity of $J(\lambda)$. The product
of two nonnegative decreasing convex functions is convex
by interpolating each separately. Use $w(0)=1/4$ and
$\lambda(0)=0$ by continuity. Only after taking the
trapezoidal upper sum do we replace $J$ at its nodes
by the interpolated bounds.

\subsection{Finite verification}\label{nv:verification}

For $C_b$ take the following nodes. In each row $i$ runs
from zero through $n$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Variable & Nodes & $n$\\
\midrule
$\sqrt u$ & $0.58+3.85\,i/n$ & $112$\\
$x$ & $3.3(i/n)^{3/2}$ & $62$\\
$\omega$ & $1-(1-i/n)^{3/2}$ & $26$\\
$h,k,\ell$ & $\pm4.6(1-\sqrt{1-i/n})$ & $23,14,8$ respectively\\
$\theta$ & $\pm0.97\,i/n$ & $36$\\
\bottomrule
\end{tabular}
\end{center}
Divide each $\sqrt u$ interval further into $210$ equal parts
to obtain the small intervals after squaring. The $\theta$
nodes form $\mathcal A$, with no integration in $\theta$.
Omit everything outside the integration grids by positivity.
For each $b$ this gives $112\cdot62\cdot26\cdot46\cdot28\cdot16$
boxes in \eqref{nv:box}.

The accompanying script uses 116-bit Arb balls through
Python-FLINT for the upper sum and for the coefficients,
moments and outer masses of the lower sum. Each inner box
evaluation uses integer arithmetic in an embedded C++17
routine. Any choice of one available $\theta$ per box is
valid, since \eqref{nv:gain} has a maximum. The following specifies
the choice to facilitate independent replication.

\paragraph{Directed arithmetic.}
Set $R=2^{32}$ and $S=2^{48}$. Apart from masses and lookup
tables, encode a real input $z'$ as the integer
$a=\lfloor\operatorname{mid}(R z')+1/2\rfloor$, where
$\operatorname{mid}$ denotes the ball midpoint. Check
$|Rz'-a|<1$ by ball arithmetic. Write $\operatorname{tz}$ for
truncation toward zero. Products in these units are formed
as $\operatorname{tz}(ab/R)$. Index the six entries of $X_*$
from $0$ to $5$. With $a_i,t_i$ encoding $\alpha_i$ and
$\mathbb E_*[(X_*)_i]$, respectively, choose a row minimizing
\[
      a_0+\sum_{i=1}^4\operatorname{tz}(a_i t_i/R)
                       +a_5 t_5/R .
\]
In ties prefer the larger $a_5$, then smaller $|\theta|$,
then the nonnegative sign. This is implemented as the lower
envelope of lines in $t_5/R$, using integer cross products.
Only membership of the selected row in the checked list is
needed for validity. Evaluate its bound allowing for all
rounding as follows. Write $B_0(a)=1+\lfloor |a|/R\rfloor$.
All error allowances
below are in units $1/R$.
\begin{itemize}
\item For $\mu$ and $\eta$ the product of a coefficient
represented by $a$ and a mean or an upper endpoint has
error at most $7+B_0(a)$. Indeed the second factor has
absolute value at most five, and truncation itself costs
at most one unit. For a signed interval of $h,k,\ell$ use
its largest absolute endpoint in $\eta$.
\item For the second moments of $X_*$, the squares and the
cross term $\mathbb E_*(x^2\omega)$ are supplied directly.
All other cross terms are products of means, with errors
at most $12$ after truncation since both means and their
rounded values have magnitude at most five. Each true
second moment has magnitude at most $25$. Thus for
$\sigma$ allow $27+12B_0(a)$ per term with coefficient
represented by $a$. For the first term inside parentheses
in \eqref{nv:box} both factors are supplied directly.
With $a$ representing $\mathbb E_*[\lambda_-^{-2}]$
allow $27+B_0(a)$.
\item Use upper bounds for $\mu+\eta$ and for $\sigma$.
For subtraction of $\mu^2$ take the computed absolute value
of $\mu$ less its error allowance, clip to $[0,1024]$,
square and truncate down. Use the positive part of the
resulting upper bound on $\sigma-\mu^2$, and round the
division by two upward in the argument of the decreasing
exponential.
\end{itemize}

The tables are for $Q$ on $[-8,8]$ and $\exp(-t)$ on
$[0,24]$, at spacing $1/1024$. The values and absolute
derivatives are rounded down in units $1/R$ by ball
arithmetic. On a subinterval $[a_1,a_2]$ use the right
value plus $a_2-t$ times the smaller of the absolute
derivatives at the two endpoints, truncating down. This
bounds the function below since the absolute derivative
has its minimum at an endpoint. Use zero at and beyond
the right end of the table, and the left value below the
left end. Multiply the two resulting lower bounds and
truncate down in units $1/R$.

The $(x,\omega)$ masses and $(h,k,\ell)$ masses are
each rounded down in units $1/S$. Sum the products of the
latter with the box bounds, omitting $m_*$ in
\eqref{nv:box}, in units $1/(RS)$. Multiplication by
the $(x,\omega)$ mass is followed by truncation downward
in those same units. After summing over $(x,\omega)$
truncate down to units $2^{-52}$. Finally multiply by
the $u$ mass and sum over the $u$ intervals by ball
arithmetic.

\paragraph{Integer sizes.}
The input magnitudes are checked. Rows with an absolute
coefficient or radius above $2^{15}-1$ may be omitted.
The remaining $\alpha_i,\beta_{ij},\rho_i$ are bounded
in integer units by $2^{15}R$.
The input representing $\mathbb E_*[\lambda_-^{-2}]$
is bounded by $256R$. The first and second moment sums
fit in signed 64-bit integers, since each has at most
$21$ terms of size at most $26\cdot2^{15}R$ each.
The error allowances, sums with those errors and the
clipped square also fit. In choosing the line, each
intercept in integer units has magnitude at most
$21\cdot2^{15}R$ and each slope at most $2^{15}R$.
Cross products of differences, as well as products for
comparing with the rounded mean of $\ell$, are below
$2^{104}$ in magnitude. For these and all wide products
the routine uses signed 128-bit integers. The two lists
of inner masses each sum to at most one, and each
$(x,\omega)$ mass is at most $1/8$. Hence the products
of the inner accumulations with these masses before
division by $S$ are at most $RS^2/8=2^{125}$.
The two threads sum disjoint sets of $(x,\omega)$ cells
and add the integer totals exactly.

\newpage
\paragraph{Running the verification.}
Run \texttt{python3 verify\_lower.py} with Python 3.10 or later,
Python-FLINT and assertions enabled. A C++17 compiler named
\texttt{c++} with signed 128-bit integers and threads is needed.
The script compiles the embedded routine in a temporary directory
and uses no input data files.

\paragraph{Certified inequalities.}
Each tabulated inequality is strict in the indicated direction.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$b$ & Upper $U_b$ & Lower $C_b$ & Lower $\mathcal H_b$\\
\midrule
$8.573$ & $0.00671190091331$ & $0.000050922088$ & $0.41023147667$\\
$9$ & $0.00590832104041$ & $0.000039954136$ & $0.42065903405$\\
\bottomrule
\end{tabular}
\end{center}
Here the last column uses
$\mathcal H_b\ge\sqrt{b/(16\pi)}(1-U_b+C_b)$ by
\eqref{nv:return} and \eqref{nv:gain}.
Substituting just this rounded column into \eqref{eq:ratio}
gives
\begin{align*}
 \mathcal R_* &>
 \frac{17\cdot0.41023147667+4\cdot0.42065903405}
      {17(3+8.573/4)}\\
      &=\frac{865657123959}{8743525000000}
       =0.0990055+\frac{119143}{17487050000000}.
\end{align*}
This proves Proposition~\ref{nv:main}.

\section*{Disclosure}
Erdit Hoxha is the named contributor. OpenAI Codex (GPT-6),
including parallel agents, generated the arguments, manuscript
and numerical verification code and performed the checks.
Independent human review is pending. The computation certifies
specified inequalities conditional on the analytic reductions
and the arithmetic implementation. The proof has not been
formalized in a proof assistant.

\end{document}